\documentclass[10pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm]{geometry}
\usepackage{booktabs,array,longtable}
\usepackage{xcolor}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{times}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Chunqing Liu; Chuyu Liu},pdftitle={Cross-Scale Integral Realization in Quadratic-Rotation First-Entrance Matrices}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Rr}{\mathbb R}
\newcommand{\sat}{\operatorname{sat}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\SNF}{\operatorname{SNF}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}

\newcommand{\modq}[2]{[#1]_{#2}}
\DeclareFontShape{OMS}{cmsy}{m}{n}{<->cmsy10}{}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<->msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<->msam10}{}
\allowdisplaybreaks[1]
\title{Cross-Scale Integral Realization in Quadratic-Rotation First-Entrance Matrices:\\ Complete Smith Forms and Sharp Saturation Obstructions}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study simultaneous integral realization at adjacent convergent scales of strictly positive first-entrance matrices for irrational rotations. The problem retains the prescribed map on row addresses; it is not a comparison of independently diagonalized matrices. For every integer metallic parameter $a\ge2$ we determine the complete Smith normal form at every scale, give a joint integral basis for the relevant edge coordinates, and compute both the compatibility quotient and the exact minimum $\ell^1$ witness cost for jointly attainable adjacent-scale values. For the fixed rotation $\theta=6+3\sqrt3=1+[\overline{10,5}]$ a qualitatively different phenomenon occurs. On the sufficiently late reverse edges indexed by $n\equiv2\pmod6$, let $m$ be the coarse convergent denominator, $P$ the prescribed parent image of the fine relation lattice, $Q=\sat P$, and $R$ the coarse relation lattice. The finite kernel $B=Q/(P+(R\cap Q))$ of the map between the unsaturated and saturated compatibility quotients and the saturation quotient $Q/P$ satisfy, respectively,

\[
\log\exp H=\frac{(\log m)^2}{\log(2+\sqrt3)}+O(\log m),\qquad H\in\{B,Q/P\}.
\]
We prove the matching upper divisibility bound at all primes simultaneously and exponential-in-depth lower bounds on primary multiplicities that survive the old relations. A finite system of actual row events, integer marginal fillings and a retained row-sum constraint supplies the proof. The sharp formula concerns $B$ and $Q/P$; it does not assert the corresponding upper bound for the entire unsaturated compatibility quotient, nor does it extend to all periodic rotations.
\end{abstract}
\noindent\textbf{Keywords:} irrational rotation; first entrance; Smith normal form; integral lattices; simultaneous realization; saturation.

\noindent\textbf{MSC 2020:} 11J70, 11B83, 15A21, 20K01.

{\footnotesize\noindent This manuscript is licensed under the Creative Commons Attribution 4.0 International License.\par}

\section{The marked realization problem}
\label{sec:intro}
A continued-fraction denominator is both a natural return scale for an irrational rotation and a finite arithmetic address space. The latter role leads to a problem different from counting return times: can two separately obtainable integer observations be obtained from one vector of fine-scale coefficients? Answering this requires the relative position of two lattices and the actual map between their addresses. A list of invariant factors for each observation separately does not specify that relative position.

Let $\theta>1$ be irrational. We number the convergents of its regular continued fraction by $P_j/Q_j$ with $Q_{-1}=0,Q_0=1$. For each denominator $m=Q_j$, define the strictly positive first-entrance matrix
\begin{equation}\label{eq:defT}
 T_m(p,w)=\min\{t\in\Z_{\ge0}:p+mt>0,\ \modq{\lfloor(p+mt)\theta\rfloor}{m}=w\},\quad 0\le p,w<m.
\end{equation}
For a real number $x$ we write $\{x\}=x-\lfloor x\rfloor$, and for an integer $x$, $[x]_m$ denotes its least nonnegative residue. The minimum exists because the rotation by $\theta$ modulo $1$ is dense. In particular $T_1=(1)$. For $m>1$, write $h=Q_{j-1}$. In the row direction we use the fixed bijection $i\mapsto[hi]_m$, and in the column direction any one fixed labelling of the original residues. Define $F_m=\Z^m$ and $\partial_m:F_m\to Y_m=\Z^m$ by sending $e_i$ to this actual row of $T_m$. Write $R_m=\ker\partial_m$ and $L_m=\im\partial_m$. The column relabelling changes neither the kernel nor the image up to canonical isomorphism.

For a successive denominator $N=Q_{j+1}$, the marked parent map is prescribed, not chosen to optimize a Smith form:
\begin{equation}\label{eq:parent}
 U:F_N\longrightarrow F_m,\qquad Ue_i=e_{\lfloor mi/N\rfloor}.
\end{equation}
It is surjective (the case $m=1$ is immediate). We work in the row-coefficient lattices with their original relabelling throughout. For $R=R_m$ and $R'=R_N$, introduce
\begin{equation}\label{eq:groups}
 \begin{aligned}
 P&=UR', & Q&=\sat_{F_m}P=F_m\cap(P\otimes_\Z\Q),\\
 O&=F_m/(R+P),& G&=F_m/(R+Q),&
 B&=Q/(P+(R\cap Q)).
 \end{aligned}
\end{equation}
The group $O$ classifies the obstruction to a single witness for a pair of separately attainable row values; $G$ is the version after saturating the projected fine relation lattice. The natural homomorphism $O\to G$ yields an exact sequence
\begin{equation}\label{eq:exact}
 0\longrightarrow B\longrightarrow O\longrightarrow G\longrightarrow0.
\end{equation}
Indeed $B=(R+Q)/(R+P)$ and is finite. The quotient map restricts to a surjection of torsion subgroups: if a multiple of a lift lies in the finite kernel, a further multiple vanishes. Thus $0\to B\to\Tor O\to\Tor G\to0$ is exact. For a finite abelian group $H$, denote by $\exp H$ its exponent (equal to $1$ for $H=0$) and by $T_H(p,t)$ the number of its $p$-primary elementary divisors of exponent at least $t\ge1$. We always exclude the free part from these counts.

\begin{proposition}[Compatibility and its witnesses]\label{prop:obstruction}
The cokernel of the joint observation map $F_N\to L_m\oplus L_N$, $x\mapsto(\partial_m Ux,\partial_Nx)$, is canonically $O$. For separately attainable values $u=\partial_m x$ and $v=\partial_N y$, the obstruction is $[x-Uy]\in O$. The set of joint witnesses, when nonempty, is a coset of $R'\cap U^{-1}R$.
\end{proposition}
\begin{proof}
Changing either representative adds an element of $R+UR'$. Every class occurs by taking $v=0$. Vanishing is equivalent to $x-Uy=r+Ur'$ for $r\in R,r'\in R'$, in which case $y+r'$ is a joint witness. The formula for their differences follows from the two kernels.
\end{proof}

\subsection{Principal results and their scope}
Our first result (Theorem \ref{thm:smith}) gives the complete Smith form of \eqref{eq:defT} for all metallic rotations $\theta=(a+\sqrt{a^2+4})/2$, integers $a\ge2$, at every recurrence scale. The proof operates on a single integral basis, rather than a collection of independent prime-local bases. Theorem \ref{thm:metaljoint} then determines $O$ exactly for consecutive metallic scales and gives a constructive criterion for the common witness. Theorem \ref{thm:cost} determines the minimum coefficient cost in the original row norm, including further ancestor scales under the same successive parent maps.

The second result (Theorem \ref{thm:periodic}) concerns one genuinely two-periodic rotation, not a uniform assertion about every quadratic irrational. Put $\theta=1+[\overline{10,5}]=6+3\sqrt3$, take the reverse edges $m=Q_{2n+1}\to N=Q_{2n+2}$ with $n\equiv2\pmod6$ sufficiently large, and set $q=3n/2$, $L=N+m$, $\beta=(2-\sqrt3)^2$. The marked finite kernel $B$ satisfies a matching divisibility sandwich of the form
\[
 NL^{q-c+1}m^{q-11}\mid\exp B\mid\exp(Q/P)
 \mid C_0\,11^qN^2m^{q+C_1}L^{q+C_1}
\]
for fixed constants $c,C_0,C_1$. In addition every prime $p\mid m$ has at least $\max(1,2^{q-t-100})$ elementary divisors at threshold $t v_p(m)$, for $1\le t\le q-11$, already in $B$. The point is neither a large determinant nor a squared logarithm by itself, but simultaneous congruence obstructions for the very same fine-to-coarse parent map, with the extra denominator contribution surviving the old relation lattice.

\subsection{Relation to earlier work}
Compositions of Beatty and Wythoff sequences, Pell representations, and their continued-fraction shifts have a substantial classical theory \cite{Carlitz1972,Pell1972,Stolarsky1976,Kimberling2008}. The earlier Wythoff and golden first-entrance papers \cite{LiuWythoff,LiuGolden} concern the same sequence lineage; in particular the golden paper already obtains an exact single-scale Smith form and a common basis for its signatures. The original question recorded in OEIS A035513 \cite{OEIS035513} concerns modular coverage of two Wythoff columns, not a Smith form of least positive entrance times. The present metallic formula is an extension from the golden case, not a new version of the classical affine composition formulas. We retain the positive-time convention and the original row order in the new joint problem.

Rotation return gaps and return words are likewise classical \cite{Slater1964,JustinVuillon2000}. Christoffel matrices and Sturmian factor determinants \cite{ReutenauerShallit} involve different matrices; in particular their prefix-deletion operation combines adjacent signed maximal minors of Sturmian factor arrays, but does not specify a quotient by the fixed many-to-one map \eqref{eq:parent}. Standard Smith theory and determinant ideals \cite{Stanley2016} will be used without any claim of novelty. The synchronous descriptions of quadratic floors in \cite{SchaefferShallitZorcic} are particularly relevant to the bounded state calculations below; a synchronized description alone does not give the integer lifting or a sharp exponent.

Quadratic growth in the logarithm of an arithmetic quantity also has classical precedents: least common multiples of Lucas subsequences and shifted Lucas sequences have asymptotics on the squared index scale \cite{AkiyamaLuca,Sanna2022}. For the rotation used here, the two-step denominator propagation is the ordinary integral matrix $\left(\begin{smallmatrix}51&10\\5&1\end{smallmatrix}\right)$, whose eigenvalues are $(2\pm\sqrt3)^3$. The cokernel of a fixed-degree polynomial of its $n$th power, when considered as a fixed-dimensional integral matrix, has torsion exponent at most $\exp(O(n))$ by the minor bound. In contrast our lattice is obtained from an increasing array of first-entrance relations, through the fixed parent address map, retaining one global sum constraint. The quadratic coefficient in Theorem \ref{thm:periodic} comes from such a relative lattice calculation, not from the eigenvalues of the two-dimensional propagation alone or from a scalar least common multiple of prescribed recurrence terms.

Two further recent preprints are relevant by their registered abstracts. Cochin \cite{Cochin2026} counts binary words whose prefix proportions first cross a prescribed slope, rather than constructing the table of least positive entrance times in \eqref{eq:defT}. Bütün \cite{Butun2026} reports saturation defects for synchronized optimal Farey parent words, including unbounded indices for a family of parent lattices. Thus such defects in marked parent systems are not new as a general concept. We restrict our claims to the specific matrices, parent map and integer lattices of \eqref{eq:defT}--\eqref{eq:groups}, and the sharp coefficient for $B$ in Theorem \ref{thm:periodic}. We have compared the registered abstracts, not the full proofs of these two preprints; a theorem-level comparison with the Farey parent construction remains incomplete.

These comparisons explain the specific claims proved below. We make no general priority assertion about frameworks of common realization or about all continued-fraction systems.

\section{Metallic rotations: a common integral basis}
\label{sec:metal}
Fix an integer $a\ge2$, and set
$\theta=(a+\sqrt{a^2+4})/2$, $\alpha=\theta^{-1}=\theta-a$. Define $U_0=0,U_1=1,U_{n+1}=aU_n+U_{n-1}$, so $U_n=Q_{n-1}$. For $n\ge2$ let
$m=U_n$, $h=U_{n-1}$, $s=m-h$, $g=am+h$, $G_0=m+h$ (the subscript distinguishes this integer from the group $G$).
Write $E(i)=\lfloor\alpha i\rfloor$, $L(i)=\lfloor\theta i\rfloor$, $D(t)=2t+aL(t)$, and $C_*(N)=\max\{t\ge0:D(t)\le N\}$.
\begin{theorem}[Complete Smith form]\label{thm:smith}
For every $a\ge2$ and $n\ge2$, set
\begin{gather*}
 H=E(s),\quad A=C_*(h),\quad B_0=E(H+1),\quad C=C_*(m),\quad J=h-1-A,\\
 I=B_0-A,\quad d=H-I,\quad w=C-B_0,\quad
 r=H+h+1-B_0,\quad u=h+1-A,\quad c=m-r .
\end{gather*}
All the following multiplicities are nonnegative, and
\begin{equation}\label{eq:smith}
 \boxed{\SNF(T_m)=\operatorname{diag}\bigl(1^{[u]},(hm)^{[d-w]},(hmG_0)^{[w]},0^{[c]}\bigr).}
\end{equation}
Here $x^{[k]}$ means $k$ copies of $x$. For $n=1$ the matrix is $(1)$. In particular the determinant ideals, with $\Delta_0=1$, are given by
\begin{equation}\label{eq:detideal}
 \Delta_i=\begin{cases}
 (hm)^{(i-u)_+}G_0^{(i-r+w)_+},&0\le i\le r,\\
 0,&r<i\le m .
 \end{cases}
\end{equation}
\end{theorem}

\subsection{The actual entrance formula}
\begin{lemma}\label{lem:entrance}
Put $\sigma=(-1)^n$ and $\varepsilon=n\bmod 2$. Use the fixed address change
$p=[hi]_m$, $w=[h(y+\varepsilon h)]_m$. For $i>0$ put
$c_i=ai+2E(i)+1$ and $x=[y+E(i)]_m$. The reindexed table $\widetilde T$ satisfies
\begin{equation}\label{eq:metal-entrance}
 \begin{aligned}
 \widetilde T(0,y)&=y+h-m\ind{y>s},\\
 \widetilde T(i,y)&=x+h\ind{x\ge c_i}-m\ind{x\ge c_i+s}\quad(i>0).
 \end{aligned}
\end{equation}
In the zero row the value at $y=s$ is $m$: this residue excludes time zero. For $m>1$ its original column is $w=m-1$ when $n$ is even and $w=0$ when $n$ is odd.
\end{lemma}
\begin{proof}
The recurrence gives, with $D_0=\theta+\alpha$,
\[
 D_0U_n=\theta^n-(-\alpha)^n,\qquad
 \theta U_n-U_{n+1}=-(-\alpha)^n,\qquad
 h^2-mU_{n-2}=(-1)^n.
\]
Consequently $\gcd(h,m)=1$, $h^{-1}\equiv\sigma h\pmod m$,
and $m\theta=g+\delta$, $h\theta=m-\theta\delta$ for $\delta=-\sigma\alpha^n$. The two strict estimates $m\alpha^n<1$ and $D_0(m-1)<\theta^n$ follow from the first identity and $D_0>2$. A nonzero residue $hi\pmod m$ is at distance at least $1/m$ from the adjacent integral grid after division by $m$. Since $|\alpha i-hi/m|=i|\delta|/m<1/m$, one has $E(i)=\lfloor hi/m\rfloor$ for $0\le i<m$.

Write $\ell=E(i)$, so $p+mt=hi+m(t-\ell)$. Then
\[
 (p+mt)\theta=mi+g(t-\ell)+\delta(t-\ell-\theta i).
\]
For $0\le t<m+h$, the absolute value of the last term is strictly less than $1$: both $t$ and $\ell+\theta i$ are nonnegative and at most $D_0(m-1)$. The difference vanishes only for the excluded $i=t=0$. For $i>0$, its floor equals $-\varepsilon$ before $c_i$ and $\varepsilon-1$ from $c_i$ onward. Reducing modulo $m$ and using $g\equiv h$ gives respectively $t\equiv x$ and $t\equiv x+h$. If $x<c_i$, the first representative is optimal. Otherwise the first available late representative is $x+h$ unless $x+h-m=x-s\ge c_i$, in which case the smaller representative wins. No still earlier representative is possible. For $i=0$ the first positive representative of $y+h$ modulo $m$ is used. All these candidate times are below $m+h$, so the exclusion of smaller times in that range proves the minimum.
\end{proof}

\begin{lemma}[Three actual signatures]\label{lem:atom}
Keep the zeroth row and take all consecutive forward row differences, indexed by $0\le i\le m-2$. Let $d_0=(E(i+1)-E(i))_i$ and let $e_j$ denote coordinate vectors in the difference rows. The lower part of column $y$ is
\begin{equation}\label{eq:atoms}
 C_y=d_0-h e_{\eta_y}+m Q_y=d_0-h(e_{\eta_y}+Q_y)+G_0Q_y.
\end{equation}
For $0\le y\le s$, $\eta_y=E(y)$, $Q_y=0$. For $y=m-t$, $1\le t<h$,
\begin{equation}\label{eq:params}
 \lambda_t=L(t),\quad
 \eta_t=\min(E(m-t),\lambda_t),\quad
 \kappa_t=\min(E(h-t),\lambda_t),\qquad
 Q_t=e_{\kappa_t}-e_{\lambda_t}.
\end{equation}
The endpoint tests are exactly $Q_t=0\Leftrightarrow D(t)\le h$ and $\eta_t=\lambda_t\Leftrightarrow D(t)\le m$. Every $C_y$ has coordinate sum $-1$.
\end{lemma}
\begin{proof}
If $0\le y\le s$ there is no spatial wrap in \eqref{eq:metal-entrance}. The first test for $i>0$ becomes $y>L(i)$, or $i\le E(y)$; the second is false. Include row zero to get $\widetilde T(i,y)=y+E(i)+h\ind{i\le E(y)}$. If $y=m-t$, wrap occurs exactly when $E(i)\ge t$, equivalently $i>\lambda_t$. After wrapping both time tests fail. Before it the first and second prefixes end at $\eta_t$ and $\kappa_t$, respectively. Thus
\[
 \widetilde T(i,m-t)=m-t+E(i)-m\ind{i>\lambda_t}
             +h\ind{i\le\eta_t}-m\ind{i\le\kappa_t}.
\]
Taking differences proves \eqref{eq:atoms}. All $E$ indices are at most $h-1\le m-2$. For the $L(t)$ indices, $\theta(h-1)\le m+\alpha^{n-1}-\theta<m-1$ in the nonempty high range. The sum of $d_0$ is $h-1$. To obtain the exact thresholds, for $t>0$ use
$\theta L(t)=aL(t)+t-\alpha\{\theta t\}$, whence for integer $N\ge t$
\[
 E(N-t)\ge L(t)\iff N-t\ge\lceil\theta L(t)\rceil
 \iff N\ge2t+aL(t).
\]
This proves both tests.
\end{proof}

\subsection{Endpoint geometry and Smith reduction}
\begin{proof}[Proof of Theorem \ref{thm:smith}]
We have $E(0)=E(1)=0$. Column $1$ minus column $0$ in the difference table gives a unit in the zeroth row and vanishes elsewhere. Split it off. Next $C_0$ has sum $-1$, so it, together with $f_j=e_j-e_0$ ($1\le j\le m-2$), is an integer basis of the lower row space. Writing $f_0=0$ and subtracting columns from $C_0$ splits off the second unit. The remaining columns, up to signs, are
\begin{equation}\label{eq:reduced}
 h f_{E(y)}\ (2\le y\le s),\qquad
 V_t=h f_{\eta_t}+m(f_{\lambda_t}-f_{\kappa_t})\ (1\le t<h).
\end{equation}
Since $m\ge2h$, we have $E(h-t)\le H\le E(m-t)$. The low columns cover every $j=1,\ldots,H$; retain one $hf_j$ and subtract duplicates. The fibre of $E$ at $j\ge1$ is $[L(j)+1,L(j+1)]$ on the integers. The thresholds of Lemma \ref{lem:atom} and $L(t)\le H\Leftrightarrow t\le E(H+1)$ give
$0\le A\le B_0\le C\le h-1$ (use $H+1\le h$ and $D(h)>m$). Thus $V_t$ for $t\le A$ is a low column; $A<t\le B_0$ is an internal edge with $\eta=\lambda\le H$; $B_0<t\le C$ has $\eta=\lambda>H$; and $t>C$ has $\kappa\le H\le\eta<\lambda$.

The actual marks $\eta$ exhaust $[0,J]$. For $0<i<m$ and $0<t<h$, the same coprime-grid estimate as above gives $E(i)=\lfloor hi/m\rfloor$, $L(t)=\lfloor mt/h\rfloor$, hence $E(m-t)=h-1-E(t)$ and $L(h-t)=m-1-L(t)$. A high mark reaches $j\in[1,h-1]$ exactly when the interval $E(j)+1\le t\le m-L(j)-1$ contains an integer. Taking $j=h-v$ turns this into $E(h-v)<L(v)$, or $v>A$. The lower bound for $t$ lies in $[1,h-1]$ and the minimum permissible $t$ already suffices whenever the interval is nonempty. The low maximum $H$ is also at most $J$, by the same necessary inequality with $t=h$. If $h=1$, both are zero. As $y$ increases, the marks start at $0$ and can increase by at most one at a step. This proves the interval assertion. Moreover, if a late edge exists, $E(m-C-1)<L(C+1)$ and the monotonicity of the prefix bounds imply
\begin{equation}\label{eq:late}
 \lambda_t>J\quad(t>C).
\end{equation}

For every $A<t\le B_0$, change the low coordinate $f_{\lambda_t}$ into $f_{\lambda_t}-f_{\kappa_t}$. The $\lambda_t$ are distinct and $\kappa_t<\lambda_t$, so this is a single unit triangular basis change. Make the matching change of low columns, and subtract the former $hf_{\lambda_t}$ from $V_t$. Each such pair contributes $(h,m)$ in one direction; B\'ezout gives $(1,0)$. In this way the $I$ internal edges split off $I$ units and $I$ null columns and leave $d=H-I$ entries $h$. All former low $h$-columns remain integral combinations of the new columns.

Let $X=[H+1,J]$, $\Lambda=\{\lambda_t:B_0<t\le C\}$. On each $j\in\Lambda$ put $z_j=f_j-f_{\kappa_t}$ for the unique corresponding $t$, otherwise put $z_j=f_j$. For $t>C$ put $v_t=f_{\lambda_t}-f_{\kappa_t}$. All new leading indices are distinct by \eqref{eq:late}, and the changed lower terms are in the low section, so these vectors belong to one integral basis. Clear remaining low terms against the retained columns. The middle columns become $G_0z_j$, $j\in\Lambda$; the late columns become $mv_t$ if $\eta_t\le H$, and $hz_{\eta_t}+mv_t$ otherwise. For each $j\in X$ receiving $k>0$ late columns, subtract the first from the others and split off $k-1$ copies of $m$; the remaining vector $(h,m)$ is primitive. If $j\notin\Lambda$ it yields a unit and an empty row. If $j\in\Lambda$, the two columns have determinant of absolute value $mG_0$ and one is primitive, hence give $(1,mG_0)$. For $k=0$, full mark coverage forces $j\in\Lambda$, and the entry is $G_0$.

There are $r=2+H+(C-B_0)+(h-1-C)$ nonzero directions and $w=C-B_0$ factors carrying $G_0$. The number carrying $m$ is
$h-1-C-(J-H-w)=H+A-B_0=d$, also the number carrying $h$. Since $aC\le L(C)\le h-1$ when $C>0$, and $H=\lfloor hs/m\rfloor\ge\lfloor h/2\rfloor$, one gets $C\le H$, so $d-w=H+A-C\ge0$. The three integers $h,m,G_0$ are pairwise coprime. On any two diagonal entries, unimodular operations replace them by their gcd and lcm. Successive such operations order all prime valuations simultaneously and yield \eqref{eq:smith}, with $u=r-d$. The missing directions and discarded columns give the zero multiplicity $c$. Products of initial invariant factors give \eqref{eq:detideal}.
\end{proof}

\begin{remark}
This is an integral reduction, not merely a juxtaposition of reductions modulo $h,m,G_0$. For instance for $a=2$ the following values include the degenerate initial cases. An explicit common basis also yields the usual coordinatewise divisibility test for any integer right-hand side.
\[
\begin{array}{c|r|rrrr|rrrr}
 n&m&H&A&B_0&C&u&d&w&c\\\hline
 2&2&0&0&0&0&2&0&0&0\\
 3&5&1&0&0&0&3&1&0&1\\
 4&12&2&0&1&2&6&1&1&5\\
 5&29&7&2&3&4&11&6&1&12\\
 6&70&16&4&7&10&26&13&3&31
\end{array}
\]
\end{remark}

\begin{lemma}[Four-step endpoint recursion]\label{lem:cut}
Let $C_n=C_*(U_n)$; for $n\ge1$,
\begin{equation}\label{eq:four}
 C_n=a\!\sum_{i=n-3,n-7,\ldots\ge1}U_i,\qquad C_{n+4}=C_n+aU_{n+1}.
\end{equation}
Also, for $n\ge2$,
\begin{equation}\label{eq:cutident}
\begin{aligned}
 C_{n+1}+C_{n-1}&=U_{n-1}-\ind{2\mid n},\\
 L(C_n)&=C_{n+1}-a\ind{n\equiv3\ (4)}-\ind{n\ge5,\ n\text{ odd}},\\
 L(C_n+1)&=C_{n+1}+a(1-\ind{n\equiv3\ (4)})+\ind{4\mid n}.
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Call the sum in \eqref{eq:four} $c_n$. Telescoping with $aU_i=U_{i+1}-U_{i-1}$ gives the first identity of \eqref{eq:cutident}, and the recurrence
$c_{n+1}=a c_n+c_{n-1}+a\ind{n\equiv3\ (4)}$. From the Binet identity,
$\alpha c_n=c_{n-1}+(-1)^n S_n$ with $S_n=a\sum_{i=n-3,n-7,\ldots\ge1}\alpha^i$. If $4\mid n$, then $1-\alpha^2\le S_n<1/(1+\alpha^2)$ and $1<S_n+\alpha<2$. If $n\equiv2\pmod4$, $0\le S_n<\alpha^2/(1+\alpha^2)<1-\alpha$. On odd layers $0\le S_n<\alpha/(1+\alpha^2)<\alpha$, with strict positivity exactly for $n\ge5$. Computing the two floors yields the remaining two identities for $c_n$. Now $U_n=c_{n+2}+c_n+\ind{n\text{ odd}}$ gives
\[
\begin{aligned}
 U_n-D(c_n)&=\ind{n\text{ odd}}+a\ind{n\equiv2\ (4)}
    +a^2\ind{n\equiv3\ (4)}+a\ind{n\ge5,\ n\text{ odd}},\\
 D(c_n+1)-U_n&=a^2+2+a\ind{4\mid n}-\ind{n\text{ odd}}
    -a\ind{n\equiv2\ (4)}-a^2\ind{n\equiv3\ (4)}.
\end{aligned}
\]
The first is nonnegative and the second positive in all cases. Since $D$ is strictly increasing, $C_n=c_n$. The first layer is immediate.
\end{proof}

\section{Adjacent metallic scales: exact common realization}
\label{sec:joint}
Continue with $a\ge2$, $n\ge2$, and $h=U_{n-1}$, $m=U_n$, $M=U_{n+1}$. We use $U$ for the parent map \eqref{eq:parent} from $M$ to $m$; primes on quantities from Section \ref{sec:metal} denote their values at $M$. In particular $C'=C_{n+1}$, $A'=C_n$, $J'=m-1-C_n$. The true parent cuts are
$K_i=\lceil Mi/m\rceil$ ($1\le i<m$), $K_0=0,K_m=M$. Because $\gcd(M,m)=1$, $K_i-1=L(i)$ for $1\le i<m$, and $Ue_t=e_{\lfloor mt/M\rfloor}$. The parent fibre at $i$ is $[K_i,K_{i+1})$. Its width equals $a+d(m-1-i)$ for $d(j)=\lfloor h(j+1)/m\rfloor-\lfloor hj/m\rfloor$. Indeed $\lceil hi/m\rceil=h-\lfloor h(m-i)/m\rfloor$. Thus the fine difference word is obtained in reverse coarse order by replacing a bit $d$ with $0^{a+d-1}1$; the final step belongs to the word, but not to the open row difference. This is an exact marked refinement, not a choice of representatives after computing Smith forms.

Define $\Lambda=\{L(t):1\le t\le C,\ L(t)>H\}$ and
$\Gamma=[H+1,J]\setminus\Lambda$ (integer intervals). For $g\in\Gamma$ write $I_g=\{C<t<h:\eta_t=g\}$, and similarly $I'_g$ for $g\in\Gamma'$ at the next scale. Every such fibre is nonempty by the mark coverage. $R=R_m$, $R'=R_M$. A useful integer coordinate on the sum-zero row coefficients is $z_j(x)=\sum_{i>j}x_i$ ($0\le j\le m-2$), with $v_j(x)=z_j(x)-z_0(x)$. The total sum together with $z_j$ is an integral coordinate system.

\begin{theorem}[Common obstruction group]\label{thm:metaljoint}
Let $s_0=|\Gamma'|$ and $r_m=\rank T_m$. Then the saturation of the projected relation lattice splits integrally from the old relations: there exists a free summand $W$ with
\begin{equation}\label{eq:metaljoint}
 UR'=mQ,\qquad F_m=R\oplus Q\oplus W,\qquad
 O\simeq\Z^{r_m-s_0}\oplus(\Z/m\Z)^{s_0}.
\end{equation}
Here $Q=\sat UR'$ and $W\simeq\Z^{r_m-s_0}$. There is a simultaneous integer left inverse for the displayed summand $Q$ in the original coarse coordinates. In particular the obstruction in Proposition \ref{prop:obstruction}, after rational compatibility, is exactly a family of $s_0$ congruences modulo $m$.
\end{theorem}

\begin{proof}
First read $R'$ in the fine tail coordinates $z'_j,v'_j$. Column $1$ minus column $0$ forces the total sum to vanish. Pairing with \eqref{eq:reduced} at scale $M$ gives $v'_j=0$ for $0\le j\le H'$ and
$m v'_{\eta_t}+M(v'_{\lambda_t}-v'_{\kappa_t})=0$. All $\kappa_t\le H'$, so the early $L(t)$ coordinates vanish. A late edge with mark in $[0,H']$ or in $\Lambda'$ has $v'_{L(t)}=0$. For each remaining mark $g\in\Gamma'$ the complete equations are
$v'_g=-Mk_g$, $v'_{L(t)}=mk_g$ for $t\in I'_g$, with arbitrary $k_g\in\Z$. These follow using $\gcd(m,M)=1$; all remaining unused difference coordinates are free. The pairing with column $0$, using the actual jump positions of the fine $E$ word, gives
\[
 \sum_{t=1}^{m-1}z'_{L(t)}-m z'_0=0,\qquad
 z'_0=\sum_{t=1}^{m-1}v'_{L(t)} .
\]
Conversely these conditions reconstruct every relation via the inverse tail coordinates. By the parent cuts $L(t)$, the projected coarse tail at $j$ is $z'_{L(j+1)}$. Therefore the image $UR'$ in coarse tail coordinates consists exactly of
$m\sum_{g\in\Gamma'}\Z(\mathbf1_{I'_g}+|I'_g|\mathbf1)$, with the coordinates indexed by $t=j+1$. We must still check relative primitivity after imposing the old relations.

For $g\in\Gamma'$ set $l=m-1-g$, and let $S$ be the set of these $l$. We claim
\begin{equation}\label{eq:fibres}
 1\le l<h,\qquad I'_g=[L(l)+1,L(l+1)]\cap[1,m-1],\qquad
 \max I_g\notin S\quad(g\in\Gamma).
\end{equation}
To prove the first two, $E(M-v)=m-1-E(v)$ means that the fine group is the fibre $E(v)=l$ with $v>C'$. Nonemptiness implies $0\le l<h$, and $g\le J'$ implies $l\ge C=C_n$. If $n$ is even, \eqref{eq:cutident} gives $L(C)=C'$. If $n$ is odd, $L(C')=C_{n+2}=J'$; then $J'$ is either low or in $\Lambda'$, hence $l>C$, and $L(C+1)\ge C'$. Thus $L(l)\ge C'$ in both cases. For $n\ge3$ we have $C'\ge1$, which excludes $l=0$. For $n=2$, $\Gamma'$ is empty ($H'=J'=a-1$). The first two assertions follow from the fibre formula.

For the last assertion, put $b=h-1-g$. The old group is the fibre $E(t)=b$ intersected with $[C+1,h-1]$. If the right endpoint is $t=L(b+1)\le h-1$, then $1\le b+1<h$ and $m-1-t=L(h-b-1)$. If this latter point is in $[H'+1,J']$, \eqref{eq:late} at the next scale implies $h-b-1\le C'$ and the point is in $\Lambda'$; in either case it cannot be in $\Gamma'$. If the right endpoint is cut at $h-1$, then $E(m-h+1)>E(m-h)$. Using $E(i)=\lfloor hi/m\rfloor$ and $[h(m-h)]_m=[-(-1)^n]_m$, this implies $n$ is even (the case requires $h\ge2$, hence $h+1<m$). Now $m^2-Mh=-1$ and $H'=m-h$, so $m-1-(h-1)=H'$ cannot be in $\Gamma'$. This proves \eqref{eq:fibres}.

For $l\in S$ let $q_l$ be the sum-zero coarse row vector with
$z_j(q_l)=|I'_{m-1-l}|+\ind{j+1\in I'_{m-1-l}}$.
The preceding calculation gives $UR'=m\sum_l\Z q_l$. Because $1\notin I'_g$, the exact fibre endpoints imply $v_{L(t)}(q_l)=\ind{t=l}$ for $1\le t<h$. The same relation calculation at the old scale shows that $v_{L(t)}(x)$ is constant on every $I_g$, and zero outside their union, for every $x\in R$. Define the following simultaneous integer readers:
\begin{equation}\label{eq:chi}
 \chi_l(x)=\begin{cases}
 v_{L(l)}(x)-v_{L(\max I_g)}(x),&l\in I_g,\ g\in\Gamma,\\
 v_{L(l)}(x),&l\notin\bigcup_{g\in\Gamma}I_g .
 \end{cases}
\end{equation}
All annihilate $R$, and by \eqref{eq:fibres} satisfy $\chi_l(q_t)=\ind{l=t}$. Thus their span is primitive in $F_m/R$, which is free (isomorphic to $L_m$). It is primitive also in $F_m$, has zero intersection with $R$, and equals $Q$. Lift a basis of the free complementary quotient to obtain $W$. This proves \eqref{eq:metaljoint}. Rational compatibility means that the $W$ component of the obstruction representative vanishes; the remaining exact conditions are $\chi_l(x-Uy)\equiv0\pmod m$.
\end{proof}

\begin{theorem}[Original-row reconstruction and minimum cost]\label{thm:cost}
Partition $[0,M-1]\cap\Z$ into intervals $\mathcal I$ by placing a cut after each index in
\[
 \mathcal B=[0,J']\cup\{L(t):1\le t<m\}\subset[0,M-2].
\]
For the joint map $D_*=(\partial_m U,\partial_M)$ one has
\begin{equation}\label{eq:jointker}
 \ker D_*=\bigoplus_{j\notin\mathcal B,\ 0\le j\le M-2}\Z(e_{j+1}-e_j),
 \qquad
 \rank D_*=m+1+J'-C'=\rank T_M+s_0.
\end{equation}
A rationally attainable pair uniquely determines a number $b_I$, the sum of the original coefficients on each $I\in\mathcal I$. It is integrally attainable exactly when all $b_I\in\Z$. For an integrally attainable pair $(u,v)$ the sharp cost is
\begin{equation}\label{eq:cost}
 \min_{D_*x=(u,v),\ x\in\Z^M}\sum_i|x_i|
 =\sum_{I\in\mathcal I}|b_I|
 =\min_{D_*x=(u,v),\ x\in\Rr^M}\sum_i|x_i|.
\end{equation}
Moreover $Ux$ is uniquely determined by the pair; successive specified earlier ancestors require only checking that vector and its aggregations. Their addition does not change the witness cost of a nonempty feasible set.
\end{theorem}
\begin{proof}
By Theorem \ref{thm:metaljoint}, $R\cap UR'=0$, so $\ker D_*=R'\cap\ker U$. In the tail coordinates $z'_{L(t)}=0$ for all $1\le t<m$. Every $k_g=0$ by the left inverse, hence $z'_0=0$; all marks in $[0,J']$ are covered, so all those $z'_j$ vanish. Conversely total sum zero and these vanishing cut coordinates imply the fine relation equations and $Ux=0$. Every unspecified tail coordinate corresponds exactly to a difference $e_{j+1}-e_j$. The $C'$ early endpoints are precisely the $L(t)$ not exceeding $J'$, giving the rank count in \eqref{eq:jointker}. All row pairs within each interval coincide, and one representative per interval is rationally independent. The pair therefore determines their totals uniquely. The triangle inequality yields the lower bound, and assigning each $b_I$ to a single row in its interval attains it with integral coefficients whenever applicable. The equality $U\ker D_*=0$ gives uniqueness of parent coefficients.
\end{proof}

In fact parent reconstruction extends integrally to all of $L_m\oplus L_M$. Fix the decomposition \eqref{eq:metaljoint}; invert $\partial_m$ on $Q\oplus W$ to get $s:L_m\to Q\oplus W$. Set $r(\partial_M y)=\operatorname{pr}_R Uy$, well-defined since $UR'=mQ$. Then $\Psi(u,v)=s(u)+r(v)$ satisfies $\Psi(D_*x)=Ux$. If $A$ is the composition of previous aggregations and row observations into the direct sum $L_{\rm anc}$ of the earlier attainable image lattices, the integral shear
$(w,u,v)\mapsto(w-A\Psi(u,v),u,v)$ sends the entire multi-level common image to $0\oplus\im D_*$. Thus the compatibility quotient inside separately attainable values at these levels is $L_{\rm anc}\oplus O$. This does not assert that any shear of the ambient row-value lattices is unimodular outside the attainable lattices.

\begin{example}[Silver scales $12\to29$]
Here $h=5$, $J'=9$, $C'=4$, $\Gamma'=\{8\}$, so $l=3$ and $I'_8=\{8,9\}$. The coarse group is $\Gamma=\{3\}$ with $I_3=\{3,4\}$. The reader $\chi_3=v_7-v_9$ annihilates $R_{12}$. The vector $q_3=-2e_0-e_7+e_9+2e_{11}$ satisfies $\chi_3(q_3)=1$. In the original marked parent geometry,
\[
 O=\Z^6\oplus\Z/12\Z,\qquad \rank D_*=18 .
\]
Thus $(\partial_{12}q_3,0)$ is an actual pair with least positive compatible multiple $12$. Its obstruction is different from the single-scale Smith factor of either table. In particular $12q_3\in UR_{29}$ but $12q_3\notin R_{12}$. The other direction fails in general as well: for $a\ge2,n\ge3$ the last two old rows coincide; the fine low column $y=a^2+1$ is constant on the parent fibres and has values differing by one on those two old parent indices. Indeed it is $y+\lfloor mt/M\rfloor+m\ind{t\le a}$ on fine row $t$, and $K_1=a+1$. Hence the old relation $e_{m-2}-e_{m-1}$ cannot be lifted even rationally to a fine relation. Both failures concern actual kernels, not an arbitrary choice of diagonal bases.
\end{example}
For the initial edge $1\to a$, the coarse observation is the total sum, and the fine zero row is $y+1$ while the other rows are $y$. Thus the obstruction is $\Z$, the single cut is $0$, and the same interval cost argument applies.

\section{A sharp obstruction on a fixed two-periodic orbit}
\label{sec:periodic}
We now change the rotation and use a fresh set of local symbols. All statements in this section and the technical appendices refer to the fixed number
$\theta=1+[\overline{10,5}]=6+3\sqrt3=[11;5,10,5,10,\ldots]$.
Put
\begin{gather}
 m=Q_{2n+1},\qquad N=Q_{2n+2},\qquad L=N+m,\qquad z=m/L,\notag\\
 \eta=(3\sqrt3-5)/2,\quad \xi=2\eta,\quad\nu=1-\xi,\quad
 D=\sqrt3/18,\quad e=\xi D,\quad\rho=(2-\sqrt3)/3,\quad
 \beta=(2-\sqrt3)^2 .\label{eq:constants}
\end{gather}
Here $P,Q,R,O,G,B$ always mean the actual lattices and groups \eqref{eq:groups} for this reverse edge. From now on $n\equiv2\pmod6$ is sufficiently large, $q=3n/2$ and $c_0$ is a sufficiently large fixed positive integer.
\begin{theorem}[Sharp marked saturation exponent]\label{thm:periodic}
Set $\tau=NL^{q-c_0+1}$. There exist fixed positive integers $C_0,C_1$ such that on all sufficiently late edges in this progression
\begin{equation}\label{eq:period-div}
 \boxed{\quad \tau m^{q-11}\mid\exp B\mid\exp(Q/P)
   \mid C_0\,11^qN^2m^{q+C_1}L^{q+C_1}.\quad}
\end{equation}
In particular, for $H\in\{B,Q/P\}$,
\begin{equation}\label{eq:period-asym}
 \log\exp H=\frac{2(\log m)^2}{\log(1/\beta)}+O(\log m)
             =\frac{(\log m)^2}{\log(2+\sqrt3)}+O(\log m).
\end{equation}
For every prime $p\mid m$ and every $1\le t\le q-11$ simultaneously, writing $O_f=\Tor O$,
\begin{equation}\label{eq:period-multip}
 \boxed{T_{O_f}(p,t v_p(m))\ge T_B(p,t v_p(m))\ge\max(1,2^{q-t-100}).}
\end{equation}
The same inequalities hold with $O_f,B$ replaced by their multiplication images $\tau O_f,\tau B$. Moreover
\begin{equation}\label{eq:period-order}
 \log|\tau B|=\Theta(2^q\log m),\qquad
 \log|\tau O_f|=\Theta(2^q\log m).
\end{equation}
No decomposition into specified equal-order cyclic summands is asserted by \eqref{eq:period-multip}. The matching upper exponent in \eqref{eq:period-asym} concerns $B,Q/P$, not the whole $O_f$.
\end{theorem}

\subsection{A first-entrance event presentation}
\begin{lemma}[All equations in the two layers]\label{lem:event}
In the fine reindexed row coefficients put
\begin{equation}\label{eq:raw}
 p_i=\lfloor mi/N\rfloor=\lfloor\eta i\rfloor,\quad
 u_i=i-2p_i,\quad c_i=5i+2p_i+1,\quad v_i=11i+2p_i+2.
\end{equation}
Let $T,A$ be the last indices with $c_i<m,c_i<N$, respectively. In a true relation all coefficients at $i\le T$ vanish. The coefficients $x_i$ for $T<i\le A$ and the sums $b_y$ of the coefficients at $i>A$ with common label $u_i=y$ give precisely the equations
\begin{equation}\label{eq:event}
 L\sum_{T<i\le A}x_i e_{u_i}-m\sum_{T<i\le A}x_i e_{[v_i]_N}
       +N\sum_y b_y e_y=0,\qquad
 \Phi(x)=\sum_{T<i\le A}(N-c_i)x_i=0 .
\end{equation}
Only labels of actual rows $i>A$ are allowed for $b_y$; heads $[v_i]_N$ are distinct among middle rows. The first equation includes total sum zero. Let
\begin{equation}\label{eq:frontcut}
 C_{\rm cut}=\#\{0\le j\le m-2:\lfloor N(j+1)/m\rfloor\le A\}.
\end{equation}
For parent outputs it suffices to specify $\sum_{p_i=j}x_i$ for $j<C_{\rm cut}$ and total sum zero. The remaining parent prefixes are independently integrally adjustable by actual repeated-row differences. A possibly incomplete middle-row parent fibre at $C_{\rm cut}$ is still included in both equations \eqref{eq:event}.
\end{lemma}
\begin{proof}
For clarity we derive the address rule for a convergent $P_j/d$ with preceding denominator $b$ and next complete quotient $X$. Put $\sigma=P_jb-P_{j-1}d$, $\ell_i=\lfloor bi/d\rfloor$, $p=[bi]_d$ and label the columns by $w=[P_j(y+(1-\sigma)b/2)]_d$. The convergent identity gives
\[
 (p+dt)\theta=P_{j-1}i+P_j(t-\ell_i)
                    +\frac{\sigma(Xi+\ell_i-t)}{dX+b}.
\]
For $0\le t<d+b$ the last term has magnitude less than one (each term in its numerator before subtraction is less than $dX+b$), and the only excluded zero-time representative is $i=t=0$. The argument of Lemma \ref{lem:entrance} now gives $x+b\ind{x\ge c_i}-d\ind{x\ge c_i+d-b}$ with $x=[y-u_i]_d$, $u_i=[\sigma b P_{j-1}i-\ell_i]_d$ and $c_i=\lfloor Xi\rfloor+\ell_i+1$ for $i>0$. The zero row is $y+b-d\ind{y>d-b}$, including the value $d$ at $y=d-b$. For both the zero row and the positive rows, the full cyclic column differences, with residue $y$ denoting entry $y$ minus entry $y-1$, are
\begin{equation}\label{eq:cycdiff}
 \mathbf1-d e_{\mu_i}
       +b\ind{i>0,\ c_i<d}(e_{u_i+c_i}-e_{u_i}),
 \quad \mu_0=1-b,\qquad
 \mu_i=\begin{cases}u_i+c_i-b,&c_i<b,\\u_i,&c_i\ge b.\end{cases}
\end{equation}
All subscripts are residues. The row sum is kept along with the full cyclic differences: in characteristic zero equality of the differences leaves a constant, which the row sum fixes. For the fine scale the phase $\sigma m P_{2n+1}$ modulo $N$ is $2^{-1}$; at the coarse scale it is $1$. This can be seen before the integer shift, where successive numerators are proportional to the adjacent denominators, and also follows from $N^2-2m(5N+m)=1$. The coprime grid and convergent error give the exact floors by comparing $m/N$ with $\eta$ (and the preceding denominator over $m$ with $\xi$); the errors are less than $N^{-2}$ and $m^{-2}$, respectively. Multiplication of the completed fine cyclic-difference labels by $2$ is a single residue permutation since $N$ is odd; it yields \eqref{eq:raw}, with head $u_i+2c_i=v_i$.

We give the explicit collision exclusion, since losing an early row would change the integer lattice. The active endpoint satisfies $A=2DN+O(1)$; all tails are in $[0,(1-\xi)N+2)$ and the heads rise with slope $11+\xi$ up to a bounded error. In the high interval above $(1-\xi)N+2$, tails are absent and heads and displaced early markers together cover at most $(3\rho+D)\xi N+O(1)<\xi N-O(1)$ labels. Therefore some difference coordinate sees only the common $\mathbf1$ term, forcing the coefficient sum to zero. Put $Z_0=N-2m$. The denominator recurrence implies $Z_0$ is a unit modulo $9$ (starting at $(N,m)=(51,5)$ and multiplication of $Z_0$ by $-4$ modulo $9$ at each step). If two positive heads, or a head and an early displaced head, collide, the difference is $v_t-v_i=lN-\epsilon 2m$ with $1\le l\le2$, $\epsilon\in\{0,1\}$. Then $t-i\equiv l\pmod2$. Since $|v_t-v_i-(11+\xi)(t-i)|<2$, it follows that
\[
 \operatorname{dist}\left(\frac{(lN-2\epsilon m)/(11+\xi)-l}{2},\Z\right)<\rho .
\]
But $1/(11+\xi)=(1-\xi)/9$, $\xi^2=2-10\xi$, and the numerator in the rational approximation to the displayed argument with denominator $9$ is congruent to $(l+2\epsilon)2^{-1}Z_0$ modulo $9$. This is nonzero. The approximation error is $O(1/N)$ because of the exact convergent error; the distance is at least $1/9-O(1/N)>\rho$, a contradiction. The estimate includes $i=0$ with auxiliary head $v_0=2$. The zero and early markers are $[v_i-2m]_N$. Wrapped ones are above all tails; the unwrapped marker of an early row is at most $u_i-2$ and hence below every tail at $t\ge i$ (use $u_t=(1-\xi)t+2\{\eta t\}$). They are distinct and have no competing head. Eliminate zero and early rows in order. For the remaining rows \eqref{eq:cycdiff} becomes the first equation of \eqref{eq:event}, with sign reversed. The row sum of the pure ramp is $N(N-1)/2$; the middle row adds $m(N-c_i)$. This follows by summing the two threshold terms over one residue cycle (the second threshold is outside the cycle for a middle row). After total sum zero the remaining row-sum equality is precisely $\Phi=0$. Summing the event equation also gives total sum zero.

The cut after $g(j)=\lfloor N(j+1)/m\rfloor$ is the actual parent cut. Within each parent fibre the tail labels rise by one; at a cut they drop by one. There are exactly two shared labels across an internal cut (the pairs $t,t+2$ with $g(j)-1\le t\le g(j)$), and no triple overlap since fibre widths are $10$ or $11$. For $g(j)>A$, both $g(j)$ and $g(j)+2$ are true pure ramp rows of the same label, whose difference changes only that parent prefix by a unit. The prefix after $g(j)=A$ must not be dropped. All anterior parent fibres are complete and see just the actual middle coefficients. A choice of a representative actual ramp row for every $b_y$ followed by these repeated-row differences achieves any allowed later prefixes. This proves all assertions.
\end{proof}

\begin{lemma}[Coarse non-jump readers]\label{lem:old}
Put $p^o_j=\lfloor\xi j\rfloor$, $u^o_j=j-p^o_j$, $c^o_j=10j+2p^o_j+1$, $v^o_j=u^o_j+c^o_j$. Write $A_o$ for the last $j$ with $c^o_j<m$. Call $j$ a non-jump when $\{\xi j\}<1-\xi$. For any two such indices with $A_o<j_0<j_1<C_{\rm cut}$, and every $Y\in R$, one has
\begin{equation}\label{eq:old-reader}
                 \sum_{j_0<j\le j_1}Y_j=0 .
\end{equation}
\end{lemma}
\begin{proof}
Apply the address proof of Lemma \ref{lem:event} at the old scale, phase $1$ and no label multiplication. The middle event then has coefficients $m+h,-h,m$ in place of $L,-m,N$ ($h=Q_{2n}$). Here the possible wrapped head collision with a displaced early marker would require $v_t^o-v_i^o=m-h$; the argument of the previous proof reduces its necessary distance to that of $(m-h)/(11+\xi)$ from an integer, at most $\rho$. But the residue of $(3m-12h)/9$ has distance at least $1/9$, because $m-h$ is a unit modulo $9$ under the two-step recurrence and $3(m-h)\not\equiv0\pmod9$. The error is $O(1/m)$. Zero and early rows again eliminate in order. The late ramp labels rise by $0$ or $1$; a non-jump is the last position of its tail class. Between these two non-jumps are complete pure-ramp classes. Wrapped middle heads lie at or below $u^o_{A_o}-1$, and unwrapped middle heads are at least $(11+\xi)e m+O(1)>2D\nu m+O(1)=u^o_{C_{\rm cut}}+O(1)$. None hits those classes, so their individual sums vanish by the event equation. Summing proves \eqref{eq:old-reader}; neither global prefix is asserted to be zero.
\end{proof}

\subsection{The geometry of the support and the two distinct denominator factors}
To explain the main mechanism before the detailed boundary computation, let $f_l(x)=l\rho+\beta x$ for $l=1,2$ and $f_w$ be their composition in word order. Define two terminal intervals
$I_0=(e,\beta)$ and $I_1=(\rho+2D\beta,\rho+\beta)$. Their images $f_w(I_r)$ are pairwise disjoint, lie within $(e,2D)$, and the remaining two branches are the images of $[e,2D]$. This uses $f_1(D)=D$, $f_2(2D)=2D$ and the strict gaps between the first terminal band and branch $1$, and between the second terminal band and branch $2$. The intervals on the lower side of $D$ are precisely $f_{1^j}(I_0)$. For $d_j=NL^j$, the terminal-band interior at depth $j$ supplies divisibility by $d_j$. In contrast, a very long boundary chain has to be solved backward, producing an additional power of $m$. The latter is not visible in a terminal-depth count alone.

\begin{lemma}[A conventional terminal factor that survives]\label{lem:tau}
For $c_0$ sufficiently large, $j=q-c_0+1$ has a cyclic factor of order $d_j=\tau$ in $B$ (indeed a direct summand of $O_f$ realized by an element of $Q$).
\end{lemma}
\begin{proof}
We give the integral interior construction. In every terminal band $Nf_w(I_r)$ of depth at most $j$, retain an interval of rows with fixed sufficiently large margins from both endpoints. Let $Y_w$ be its tail labels. Their ranges are disjoint and devoid of pure ramps. An internal head from $f_{lw}(I_r)$ belongs to $Y_w$, and all its tail preimages lie at a fixed positive distance inside the retained row interval. Indeed the slopes relating row positions to head and tail labels are $11+\xi$ and $\nu$, and the errors are uniformly bounded; enlarge the endpoint margins so the former slope times the margin exceeds the latter times the margin plus any fixed error allowance. At depth zero the internal heads fall in the pure ramps. Therefore the internal event equations have the form
\[
 L S_w x_w=m J_w(x_{1w},x_{2w}),\qquad x_{\varnothing}\in N\Z^{B_{\varnothing}},
\]
where $S_w$ sums over like tails and $J_w$ places distinct child heads on the parent labels. $S_w$ is onto and its integral kernel is generated by differences of rows with the same tail. Pick a real parent cut $i$ in the interior of a band at depth $j$, and the pair of equal-tail rows of separation $2$ straddling it. A kernel difference of this pair with coefficient $d_j$ lifts along the successive suffixes using an integral section of $S_w$ and multiplication by $z=m/L$. At suffix depth $l$ its coefficients are integral multiples of $d_l$, and its sum is zero. A pair crossing a cut is available at all affected internal parent cuts of the suffix, by the fixed error margins. Remove lower-level projected prefixes by subtracting the corresponding equal-tail lifts, in increasing depth. At each such suffix one thus attains a zero projected prefix vector, and at the root precisely $d_j e_i$ in the coarse prefix coordinates. All event equations continue to hold outside the chosen bands: outside variables are zero, internal heads either meet the preceding band with complete tail fibres or meet a pure ramp. Ramp compensation and later parent adjustment are integer operations.

The row-sum anchor is not automatic. For a single-point construction put $C_l'=\sum p_i x_i$, $D_l'=\sum i x_i$ at each suffix. The parent prefix sums give $C_j'=-d_j$, $C_l'=0$ at $l<j$; the equal-tail pair gives $D_j'=2C_j'$. Weighting the event by the labels and using total zero yields
$D'_{l-1}-2C'_{l-1}=z(11D'_l+2C'_l)$. It follows that
\[
 \Phi=-\sum_l(5D'_l+2C'_l)
     =12d_j\left(1+10z\sum_{r=0}^{j-1}(11z)^r\right).
\]
This is independent of the chosen internal cut. Subtract the lifts for two distinct interior cuts $i,i_*$ to restore $\Phi=0$. Thus the actual vector
$Z_i=e_i-e_{i+1}-e_{i_*}+e_{i_*+1}$ in $F_m$ has $d_jZ_i\in P$. It belongs to $Q$. Conversely every true integral relation has its internal row values at depth $l$ divisible by $d_l$: at depth zero the unique pure-ramp head equation forces divisibility by $N$; at a child head $mx_s=L\sum_{u_t=[v_s]_N}x_t$ and all tail preimages are internal to the preceding suffix, giving the next power by coprimality. Restricting to fixed deeper margins, differences of coarse prefix coordinates within the band are therefore divisible by $d_j$ on $P$. Take the band $f_{1^j}(I_1)$ above $D$ and choose all three cuts $i,i_*,i_0$ distinct old non-jumps. This is possible because $N\beta^q$ tends to a positive constant, while $N\beta^j$ is made arbitrarily large by the fixed $c_0$; a positive proportion of old cuts are non-jumps. By Lemma \ref{lem:old} their prefix differences vanish on $R$. For $Y=\sum_{u=0}^{m-1}Y_u e_u\in F_m$, write $s_i(Y)=\sum_{u\le i}Y_u$. The reader $s_i-s_{i_0}\pmod{d_j}$ on the actual sum of lattices kills $P$ and $R$ and takes $Z_i$ to $1$. Hence its class in the common quotient has exact order $d_j$, with a retraction to that cyclic subgroup. The class is in $B$.
\end{proof}

The boundary calculations are detailed in Appendices \ref{app:boundary}--\ref{app:compress}. They are included to specify the finite residue check, the exact lifts in the original row coordinates and the global upper bound at every prime. We summarize their logical roles here. Lemmas \ref{lem:states}--\ref{lem:anchor} give a common integer multiplier for lifting every saturated output:

\[
 D_{\rm ev}=C_2(mL)^{C_3}m^qNL^q,\qquad
 D_\Phi\mid165\cdot11^{10}Nm^{12}11^q .
\]
The product restores the row sum by an integer B\'ezout combination of two actual zero-parent event solutions. Therefore $D_\Phi D_{\rm ev}Q\subseteq P$, proving the right of \eqref{eq:period-div} after enlarging constants. Lemma \ref{lem:chain} constructs simultaneous long-chain lifts with readouts that vanish not merely on the hidden kernel $UX=0$ but for every $X\in R'$ with $UX\in R$. Lemma \ref{lem:many} then produces, for a permitted insertion length $H$, a subgroup of $B$ surjecting onto a product $(\Z/m^{q-11-H}\Z)^{D_H-1}$; $D_H$ counts zero-state insertions from two distinct endings. This yields \eqref{eq:period-multip} and, with $H=0$, the divisor $m^{q-11}\mid\exp B$. Since $\gcd(m,NL)=1$, Lemma \ref{lem:tau} gives the left of \eqref{eq:period-div}.

For the logarithmic conversion,
\[
 \binom{N}{m}=\begin{pmatrix}51&10\\5&1\end{pmatrix}^{n+1}\binom10,\qquad
 \lambda=(2+\sqrt3)^3,\qquad
 c_*=\frac{51\lambda-1}{\lambda-\lambda^{-1}}.
\]
Diagonalization gives $N=c_*\beta^{-q}+\bar c_*\beta^q$ and
$m=\eta c_*\beta^{-q}+\bar\eta\bar c_*\beta^q$, where the bar is the nontrivial quadratic conjugation. Directly $50.99963<c_*<50.99964$, $1<\eta c_*<1/\beta$, so $q=\lfloor\log_{1/\beta}m\rfloor$ for every sufficiently late layer in the progression. Taking logarithms of \eqref{eq:period-div} now proves \eqref{eq:period-asym}. In particular the quotient of its upper and lower divisibility bounds is bounded by a fixed power of $m$; the factor $11^q$ also has logarithm $O(\log m)$.

Finally the threshold bound at $t=1$, summed over $p\mid m$ with weights $v_p(m)\log p$, gives a lower bound of order $2^q\log m$ for the logarithm of both indicated multiplication images. The matching upper bound from Lemma \ref{lem:compressed} holds even for $\tau O_f$ and hence for its subgroup $\tau B$. This proves \eqref{eq:period-order} and completes Theorem \ref{thm:periodic}.

\section{What survives saturation, and what remains open}
\label{sec:conclusion}
The adjacent metallic calculation has two distinct features: an entire single-scale Smith spectrum, and a relative splitting which determines integral compatibility, all witnesses up to their joint kernel, and the exact original-coefficient cost. The sharp example on the rotation $6+3\sqrt3$ reveals a different regime. Terminal groups yield the factor $\tau=NL^{q-O(1)}$; the unbounded state-$4584$ chain introduces the additional $m^{q-O(1)}$. The latter factor persists under the old relation constraints because their specifically positioned non-jump readouts force the same vanishing. This is the aspect that cannot be decided by separately computing the Smith forms of the coarse and fine matrices.

There is an important distinction between the two-periodic upper bound and a full classification. The exact sequence \eqref{eq:exact} implies
\[
 0\le \log\exp O_f-\log\exp B\le \log\exp\Tor G .
\]
The matched leading coefficient is known for $B,Q/P$ here. We have not determined a matching exponent upper bound for the entire $O_f$, nor the relevant exponent asymptotic of $\Tor G$. The high-order estimate for the total sizes does not remove this gap. An exact small matrix of prescribed compressed marginals describes residual divisibility, but does not presently give a formula at every prime for the lower-order corrections. Likewise the proof does not establish the same asymptotic in the other residue classes of $n$, or for an arbitrary continued-fraction period.

These questions naturally ask which features of the marked refinement, beyond the individual Smith forms and the period monodromy, determine the preservation and size of integral obstructions. A broader theorem should specify the maps and common witnesses, not simply compare unmarked groups.

This article deliberately concentrates on the metallic integer parameters $a\ge2$ and the specified two-periodic orbit. A general prime-power seam algorithm for eventually periodic continued fractions and a determination of the marked golden boundary cases are outside its scope.

\section*{Acknowledgments}
We thank Clark Kimberling and the contributors to the On-Line Encyclopedia of Integer Sequences for the question and the sequence framework that motivated the earlier Wythoff and first-entrance investigations. The authors used ChatGPT and Codex to assist with this research.

\appendix
\section{The complete boundary problem}
\label{app:boundary}
All numerical inequalities used below have fixed margins; sufficiently late layers make the trace errors smaller than those margins. The notation is that of Section \ref{sec:periodic}. An event solution satisfies the first equation of \eqref{eq:event}, but need not satisfy $\Phi=0$. Anterior parent outputs are those of Lemma \ref{lem:event}; a hidden event solution has all those outputs zero.

\subsection{Terminal intervals and remaining groups}
Put $Z=N\beta^q$, $E_w=Nf_w(2D)$ for $|w|=q$. Erase all trailing $2$'s from $w$; if the remaining length is $d>0$ set $b(w)=N\beta^d(1-2D)$, and set $b(2^q)=0$. All possible nonzero middle rows lie in the following groups, each widened at both endpoints by $.21$:
\begin{equation}\label{eq:bands}
 \begin{aligned}
 D_w&=[E_w-Z(2D-e),E_w+b(w)] &&(|w|=q),\\
 Z_v&=Nf_v([e,\beta])&&(0\le |v|<q).
 \end{aligned}
\end{equation}
Here $Z_v$ names an interval rather than the scalar $Z$. Its terminal word is $v0$; the terminal word of the right part of $D_w$ is obtained by erasing trailing $2$'s. Nonempty terminal words have length at most $q$. The all-$2$ group is separate.

For a nonzero middle coefficient its head either meets a real ramp, or by the event equation and head uniqueness it meets the tail of a nonzero middle coefficient. If $u_h=v_i-lN$, the exact floors give
\begin{equation}\label{eq:tracking}
 i=l\rho N+\beta h+2\rho(\{\eta i\}+\{\eta h\}-1).
\end{equation}
Middle-row bounds from $c_i$ differ from $Ne,2DN$ by at most $.194$ at late layers. Ramp tails range from $u_{A+1}$ to $N-2m+1$ without gaps, giving the two terminal bands $NI_0,NI_1$ with endpoint errors $<.20$. Unwrapped middle heads exceed the middle tails. Wrap $l=2$ cannot hit a ramp, as $v_i-2N=u_i+2(c_i-N)\le u_i-2$ while every later tail exceeds $u_i-2$; higher wraps are excluded by $(11+\xi)2D<3$. In nonterminal steps $l=1,2$. The inequality $2\rho+.21\beta<.21$ bounds the iterative error in \eqref{eq:tracking} to depth $q$, including nonterminating paths. The right terminal intervals meeting a remaining branch merge along repeated final $2$ digits, since $f_2(2D)=2D$; this gives \eqref{eq:bands}. Adjacent gaps before enlargement are at least $N\beta^{q-1}(\rho+\beta e-\beta)>13.3$, by the two positive gaps at each branch split. After enlargement they exceed $12$. Different groups share neither parent numbers nor tail labels; except for $D_{2^q}$ they have complete parents before $C_{\rm cut}$ and no ramp tail. This argument does not require that all event paths terminate.

\subsection{Exact scaled coordinates}
For each word of length $q$ define
\begin{equation}\label{eq:trace}
 B_w^\sharp=c_*\left(2D+\rho\sum_{h=1}^q w_{q+1-h}\beta^{-h}\right),\quad
 S_w=\Tr B_w^\sharp,\quad H_w=\Tr(\eta B_w^\sharp).
\end{equation}
Trace is the sum of two quadratic embeddings. $E_w=B_w^\sharp+O(\beta^q)$ and $-.000071<\overline{B_w^\sharp}\le0$ by $\bar c_*=51-c_*>0$ and $2\bar\rho\beta/(1-\beta)=2D$, summing the conjugate digit series. Hence $|S_w-E_w|<.0001$ uniformly on late layers. For row $i=\lfloor S_w\rfloor+j$ set
\begin{equation}\label{eq:scaled}
 \begin{aligned}
 X&=[27S_w]_{27},\quad Y=[27H_w]_{27},\quad x=27j-X,\\
 y&=27\lfloor(Y+\eta x)/27+\epsilon\rfloor-Y,\quad
   -.00037<\epsilon=(\eta-\bar\eta)\overline{B_w^\sharp}\le0,\\
 U_*&=x-2y,\qquad V=11x+2y+54 .
 \end{aligned}
\end{equation}
Then $y=27(p_i-H_w)$ and $U_*$ is the scaled tail relative to $S_w-2H_w$. For source $w=ls$, subtract $lN$ from the head: the scaled head relative to $S_{s2}-2H_{s2}$ is $V$, and relative to $S_{s1}-2H_{s1}$ is $V+51\cdot27$. Indeed $(11+2\eta)B_{ls}^\sharp=l c_*\beta^{-q}+\nu B_{s2}^\sharp$; trace, and note that the two tail centres differ by $51$.

For $A_h=9\Tr(c_*\rho\beta^{-h})$, $B_h=9\Tr(\eta c_*\rho\beta^{-h})$, the initial pairs are $(41,571)$ and $(4,56)$ respectively, and the recurrence is $a_{h+2}=14a_{h+1}-a_h$. The residue pairs $C_h=(A_h,B_h)\pmod9$ for $h=1,\ldots,9$ are
\begin{equation}\label{eq:nine}
 (4,2),(6,6),(8,1),(7,8),(0,3),(2,7),(1,5),(3,0),(5,4).
\end{equation}
They repeat with period $9$. Let $V_h=(C_h,C_{h+1})$ with cyclic indices, and $\mathfrak s(w)=\sum_{h=1}^{|w|}w_{|w|+1-h}V_h\pmod9$. Since $27\Tr(2Dc_*)=265$, $27\Tr(2D\eta c_*)=26$, the first two state entries $(a,b)$ give $(X,Y)=([265+3a]_{27},[26+3b]_{27})$. The pair $D_{1s},D_{2s}$ of length-$q$ sources has state $t=\mathfrak s(s)$. Source $l$ has state $F_l(t)=t+lV_3$ since $q\equiv3\pmod9$. Appending $k$ acts by the invertible map
\[
 A_k(a,b,c,d)=(c,d,14c-a,14d-b)+kV_1\pmod9 .
\]

\subsection{Boundary candidates and integer filling}
The all-$2$ group has $(X,Y)=(22,26)$ and $5S+2H=N$. At $j=0,1,2$ values $c_i-N$ are $-5,0,7$; hence $A=\lfloor S\rfloor$. Middle candidates $j=-8,\ldots,0$ are all same-parent with tails $-186,-159,\ldots,30$. The only incoming pair is $D_{1s},D_{2s}$ for $s=2^{q-1}$. Their offsets at $j=0,1$ are respectively $(-267,30)$ and $(-240,57)$, thereafter increasing. The eight tails below $30$ have no incoming head or ramp compensation; their coefficients vanish. The head of $j=0$ itself has offset $-240$ and no tail, because the preceding group is more than $12$ rows distant; it vanishes too. Thus the group is zero and its threshold is $30$, with the first source head $30$ at $j=1$ admitted at a ramp.

Other upper groups have boundary rows $-9.1<i-S_w\le.30$. For $w=ls$, necessary head classes of a nonzero boundary row are
\begin{equation}\label{eq:classes}
 \begin{array}{c|c|c}
 k&target&V/27\\\hline
 0&Z_s&[-99.4,-66.6]\\
 1&D_{s1}&[-58.6,-15.6]\\
 2&D_{s2}&[-8,\infty).
 \end{array}
\end{equation}
For $s=2^{q-1}$ the last target is a ramp. These ranges allow dead rows, set to zero. Indeed pulling the first two targets back by \eqref{eq:tracking} gives $Nf_{ls}([e,\beta])$ and $Nf_{ls}([\rho+\beta e,\rho+\beta])$, extended by $.211$, both left of the centre. The first band relative to $E_{s2}$ is $(Z/\beta)([e,\beta]-2D)$; multiply by $\nu$, including the floor and trace errors, to obtain the first range. The second target relative to $E_{s1}$ is $Z[-(2D-e),1-2D]$; subtract $51$ for the tail-centre difference to obtain the second. Boundary heads lie in $(-102,5.4)$ before adding $51$, the first ideal lower tail is near $-99.112$, and the gap to the preceding group exceeds $12\nu-2$. The second upper band's right terminal part is longer than $41$ unless it is the all-$2$ end. These bounds exclude other targets. The limit of $N\beta^q(2D-e)$ is in $(8.8522,8.8524)$, giving the left bound $9.1$ after enlargement. The wrap number is $l$ by the centre formula and the actual positive target labels $<N$. In particular input to either of the first two targets comes exactly from the stated source pair and class.

For nonempty terminal intervals retain core rows farther than $.30$ from the ideal endpoints (upper groups use $i>S_w+.30$). The shortest ideal length exceeds $37$. A noninitial core head meets a core tail in the suffix: the left margin expands to $(11+\xi)\cdot.299>3.34$, while the suffix first tail is within $1.301\nu+2<3.05$; the right margin after floor error exceeds $1.34$, while the suffix last-tail margin needs only $1.301\nu<1.05$. Initial core heads meet actual ramps (for the lower band $(11+\xi)e>2D\nu$). Extend the cores to full interiors by increasing terminal length: in widened lower groups and upper groups with $i>S_w+.30$ retain every actual middle row whose head hits an already retained suffix tail or a ramp at length one. These intervals are continuous, since tail increments are $1$ or $-1$ with interval image and heads increase for fixed wrap. They contain the cores. No other row in these portions can be nonzero. Its head is at most $(11+\xi)\cdot.211+2<4.37$ beyond the suffix ideal tail range; any different group's tails are at distance at least $12\nu-2>7.6$. On upper left endpoints the margin $3.34$ exceeds the boundary-tail margin, excluding an accidental boundary target. Initial bands meet the correct ramp circle. Induction on terminal length proves the zero assertion.

On each interior use the bipartite graph with actual parent numbers on one side and actual tail labels on the other, one edge per row. The graph is connected: each parent fibre sees an interval, and across every adjacent cut an equal-tail pair straddles it (one side has a second row; interior length greater than three and parent width $10$ or $11$). Given marginals on the two vertex sets, integer filling is equivalent to equality of the totals, by back substitution along a spanning tree. The same holds for values in an additive subgroup of $\Q$. The minimum interior parent $p_*$ occurs at the first row strictly beyond $.30$; the lowest interior tail $u_*$ is the minimum on its first two rows. All boundary parents and tails without common interior positions are exactly those with scaled values below these thresholds, because right endpoints extend well past all boundary values.

\begin{lemma}[Reduction to boundary equations]\label{lem:boundary}
Fix an integral anterior output admitting a rational event lift. To replace that lift, solve the following boundary equations with the group totals fixed at their values in the lift: (i) prescribe each low parent marginal below $p_*$ and the separate class-$0$, class-$1$ sums (equal to the corresponding target-group sums divided by $z$); (ii) prescribe each low tail below $u_*$ to be $z$ times its unique incoming head coefficient, or zero in the absence of a head, setting to zero any head directed at a nonexistent low tail; (iii) set dead positions and the all-$2$ group to zero. A common denominator $D_0$ for such a solution suffices to give an event lift with denominator dividing $D_0NL^q$.
\end{lemma}
\begin{proof}
Fill first the deepest class-$0$ and class-$1$ target interiors, and proceed in decreasing terminal length. Parent marginals are prescribed output minus boundary contribution; tail marginals are incoming heads times $z$ minus boundary tails. All low marginals are already satisfied. Incoming totals agree with those of the original lift: the deepest targets use the specified class sums, lower suffixes use their two child totals, upper suffixes receive source totals minus the class-$0$ and class-$1$ sums. The two graph marginals therefore have equal totals. The integral tree filling supplies the interior values, introducing at most a factor $L$ per terminal length and $N$ for the final ramps. Later parent prefixes are adjusted as in Lemma \ref{lem:event}. Nonempty terminal lengths are at most $q$. The constraint $\Phi=0$ has not been imposed.
\end{proof}

\subsection{Finite elimination and the long-chain upper bound}
\begin{lemma}[Boundary control]\label{lem:states}
Any integral anterior parent output admitting a rational event lift admits one with common denominator dividing $C_2(mL)^{C_3}m^qNL^q$ for fixed positive integers $C_2,C_3$.
\end{lemma}
\begin{proof}
Call values controlled if one denominator for the entire batch divides $C_2(mL)^{C_3}$ with fixed constants. Low parent and class sums are initially controlled: they are integers or an integer divided by $z$. Use all states of the subgroup generated by the nine $V_h$ in $(\Z/9)^4$, beginning with $0000$ and successively adjoining zero through eight multiples of each generator. Four-digit strings denote states. The following entirely finite prescription specifies the row and span calculation. For each source state compute $(X,Y)$ by \eqref{eq:scaled}. Let $r$ be the first of $j=1,2$ with $10(27j-X)>81$; compute \eqref{eq:scaled} at $r,r+1$ to obtain the minimum interior parent and tail. Keep candidate $j=-9,\ldots,r-1$ only if $10(27j-X)>-2457$ and one of the class inequalities \eqref{eq:classes} holds. For class $1$ add $51\cdot27$ to the head offset. All floors in this prescription give the same integers at both extremes of the possible numerator, by bracketing $\sqrt3$ between $1732050807568/10^{12}$ and $1732050807569/10^{12}$ and $\epsilon$ between $-.00037$ and $0$. Group equal parents and tails by source number; known rows are their low-parent and class-$0$, class-$1$ indicator rows.

Initialize sets $E_t,T_t$ to positions and nonempty low-tail sums. Update all states synchronously in each round by the following rules.
\begin{enumerate}
\item Adjoin singleton rows for previously eliminated positions to the known local rows.
\item If a class-$k$ head ($k=1,2$) at offset $h'<u_*(A_k t)$ has neither potential receiving low-tail in $T_{A_kt-lV_3}$ ($l=1,2$), its value is zero or a known low tail divided by $z$. Adjoin its singleton.
\item For each possible last letter $a=1,2$ separately: an incoming head for source $l$ at a low tail can arise only from state $A_a^{-1}(F_l(t))$, class $a$. If no such retained head has that offset, adjoin the low-tail indicator (its value is zero or a known position times $z$). The inverse of $A_a$ is computed by first subtracting $aV_1$, then mapping $(c,d,e,f)$ to $(14c-e,14d-f,c,d)\pmod9$.
\item Eliminate a position or low-tail indicator if it lies in the rational span of known rows for both possibilities. For each test order columns by $(l,j)$ and cross multiply against the row having its leading nonzero entry in the same column; repeat, taking a new pivot if necessary. This integer reduction gives a zero remainder exactly for membership in the span. Update only after the round ends.
\end{enumerate}
Every local matrix has fixed finite size and integer entries; its minors and the bounded number of multiplications by $z^{\pm1}$ per round give one denominator of controlled form after any fixed number of rounds. The finite calculation, directly using these set and span operations, gives 81 states and the following invariant counts:
\[
 \begin{array}{c|rrrrrrrr}
 round&0&1&2&3&4&5&6&7\\\hline
 |E|&1278&282&123&78&63&49&46&46\\
 |T|&1086&165&31&22&18&14&13&13
 \end{array}
\]
In the fixed final sets the following are all transmissions for which both endpoints are retained. Triples give (append letter, target source number, scaled offset); a slash denotes two target choices in the same order.
\begin{center}
\small
\begin{tabular}{ll}
\toprule
 Source&target and transmission\\\midrule
0000&5187 $(1,1,-24)$\\
0063&6681 / 7512 $(2,1/2,\{-159,-132\})$\\
1248&0000 $(1,1,-69)$\\
1275&4584 $(1,2,-69)$\\
2742&4557 $(2,1,30)$\\
3600&0327 / 1248 $(2,1/2,30)$\\
4557&5187 $(2,1,-24)$\\
4584&4584 $(1,1,-132)$\\
5187&8142 / 0063 $(2,1/2,-33)$\\
5415&6681 / 7512 $(1,1/2,-159)$\\
5706&0000 $(2,1,-69)$\\
5733&4584 $(2,2,-69)$\\
8142&4584 $(2,1,-132)$\\\bottomrule
\end{tabular}
\end{center}
Both offsets in the braces occur (19 transmissions). To verify the decisive unbounded case, the surviving positions of $4584$ are $(1,-8),(1,-7),(1,-5),(2,-4)$ and surviving low-tail sums $(1,-132),(2,-69)$. In the first source, low parent $-44$ sums $-8,-7$; the eliminated tail $-105$ sums $-7,-5$ and the retained tail $-132$ sums $-8,-6$ (with $-6$ eliminated). Class $1$ has surviving positions $(1,-5),(2,-4)$, and the head of $(1,-5)$ is $-132$. These statements follow by the single substitution \eqref{eq:scaled} into the finite table. If $a(s)$ is the coefficient of $(1,-5)$ for a word of state $4584$, the three other values modulo controlled quantities are $a(s),-a(s),-a(s)$. Delete the first letter and append $1$ to obtain $s'$. For first letter $1$ the new state is $4584$ and its first source receives $-132$; for first letter $2$ the new state is $5415$ and the second-source low tail is already controlled. Thus
\begin{equation}\label{eq:chainback}
 \begin{cases}
 a(s')-z a(s)\ is controlled,&first letter=1,\\
 a(s)\ is controlled,&first letter=2 .
 \end{cases}
\end{equation}
The all-one word $1^{q-1}$ has state $1857$, not $4584$. Thus at most $q-1$ steps occur before a $2$ is encountered, and back substitution multiplies by $L/m$ at each step. All actual $4584$ values have common denominator dividing $C_2(mL)^{C_3}m^q$. Numerator powers $L$ incurred in this backward recursion cost no new denominator.

Fix these and all eliminated values as in the original rational lifting. A fixed low tail or a fixed head cuts its transmission into two local equations. The table after deleting $4584$ is a directed acyclic graph of maximum path length five. On actual words each remaining node has at most one outgoing neighbour (the append letter and actual first letter determine it), and at most one incoming neighbour (the target's last letter and common incoming source number determine the predecessor); parallel edges change neither. State acyclicity then implies actual undirected components are paths of bounded length or isolated pairs. Along each path rescale the variables at position $j$ by $z^j$ so adjacent factors of $z$ cancel. The resulting integer coefficient matrices range over a fixed finite list, even after adding extra dead-row constraints. Rational consistency comes from the old lift; solve by a nonzero maximal minor on independent rows and columns with remaining variables zero. A common multiple of this finite set of nonzero minors is a fixed integer. Rescaling costs at most a bounded power of $mL$. Thus the boundary replacement has common denominator dividing $C_2(mL)^{C_3}m^q$ (enlarge constants). Lemma \ref{lem:boundary} proves the lemma.
\end{proof}

\section{Explicit lifts, the retained anchor and old-layer detection}
\label{app:witnesses}

\subsection{Two zero-parent integer anchors}
\begin{lemma}\label{lem:anchor}
There exist two integral event solutions with all parent outputs zero and row-sum values $F_{10},F_{11}$ such that their positive gcd $D_\Phi$ satisfies $D_\Phi\mid165\cdot11^{10}Nm^{12}11^q$. For every $Y\in Q$ the integral event lift from Lemma \ref{lem:states}, multiplied by $D_\Phi$, can be adjusted by an integer zero-parent event solution to a genuine integral relation.
\end{lemma}
\begin{proof}
For $t=10,11$ let $a$ be the prefix $1211121211$ or $12212112111$ respectively, extended on the right by $2$'s to length $q-1$. Write $\partial$ for deleting the first letter and $\partial_R$ for deleting the last, and put $f=1\partial_R a$, $b=(\partial a)1$, $g=(\partial b)2$, $d=(\partial g)2$. Their states are in order $5706,0000,5187,0063,6681$ (for $t=10$) or $7512$ (for $t=11$), by the nine-period table and $q\equiv3\pmod9$. Both final source states coincide, $F_1(6681)=F_2(7512)=5760$. In the table, source $l$ refers to $D_{ls}$ for the named pair $s$; the positions are relative to $\lfloor S_{ls}\rfloor$; unlisted boundary values vanish. The head entries are (class,offset).
\begin{center}
\footnotesize
\begin{tabular}{ccrlll}
\toprule
 Pair&$l$&$j$&coefficients&tails&heads\\\midrule
$f$&1&0&$1$&39&$(2,-69)$\\
$a$&1&$-4,-1,1$&$z(1,-1,1)$&$-69,12,12$&$(1,-24),(1,867),(2,138)$\\
$b$&1&$-3,-2,0$&$z^2(1,-1,1)$&$-24,3,3$&$(1,399),(1,696),(2,-33)$\\
$g$&1&$-2,-1,0,1$&$z^3(1,-1,-1,1)$&$-15,12,-15,12$&$(1,570),(1,867),(2,-159),(2,138)$\\
$g$&2&$-3,-2,0$&$z^3(1,-1,1)$&$-33,-6,-6$&$(1,300),(1,597),(2,-132)$\\
$d$&$g_1$&$-7,-6$&$z^4(-1,1)$&$-159,-132$&$(0,-2175),(0,-1878)$\\\bottomrule
\end{tabular}
\end{center}
Here $g_1$ means the first letter of the word $g$. The six rows of the table have relative parent offsets
$(-23)$, $(-29,-29,-2)$, $(-32,-32,-5)$, $(-29,-29,-2,-2)$, $(-32,-32,-5)$, $(-20,-20)$, found from \eqref{eq:scaled}. In each group the low parent totals are zero and the remaining parent is interior. The initial tail $39$ is available in the same group's interior at position $2$. All other low tails either cancel within a group or receive the appropriate preceding head times $z$ along $f\to a\to b\to g\to d$. Here $a$ begins with $1$, $b$ with $2$, and the last two negative heads both reach $D_{g2}$. All positive class-$1$ and class-$2$ heads except $867$ lie within the interior tail coverage $[3.05,32]\cdot27$ on the actual relative grid. The two offsets $867$ are verified at position $40$ of target states $4266,1503$, with $(X,Y)=(7,5),(25,14)$; the margin to the right endpoint is greater than $.30$. The two class-$0$ head offsets divided by $27$ lie in $[-96,-71]$, the covered interior tail interval in the lower targets (computed from \eqref{eq:bands}). All positions are genuine middle rows. Separate class-$0$ and class-$1$ sums are zero for each pair. Lemma \ref{lem:boundary} with zero parent marginals gives the remaining interior values, using only cores here. Their totals vanish in every complete group. The largest boundary power is $z^4$, so multiplying by $M_0=NL^{q+4}$ gives an integral event solution. Ramp representatives and later exact repeated-row differences set the entire parent output to zero.

Compute the actual row-sum value by setting $R_g=\sum u_i x_i$ for a group. Since its sums in each parent vanish, $\sum x_i=\sum p_i x_i=0$ and $\Phi=-5\sum_g R_g$. The outgoing head moment in any constant-wrap group is $11R_g$, because $v_i=11u_i+24p_i+2$. For each pair $s$, let $H(s)$ be the sum of the moments of its class-$0$ and class-$1$ heads. Those classes separately sum to zero, so one may compute moments from the scaled offsets divided by $27$. The table gives $H(a)=-33z$, $H(b)=-11z^2$, $H(g)=-22z^3$, $H(d)=11z^4$, and all other values zero. Each pair sends $11z$ times its moment sum to the suffix upper group, except that $zH(s)$ is subtracted there and sent instead to the two deepest terminal targets (length $q$). Lower groups also send $11z$ times their moment to the lower suffix. Hence the propagation weight of a group with terminal length $j$ is $\sum_{i=0}^{j-1}(11z)^i$. If $t_s$ is the length after removing trailing $2$'s from $s$, the net contribution to the total moment from $H(s)$ is $zH(s)\sum_{i=t_s}^{q-1}(11z)^i$. This computation uses strictly decreasing terminal words plus the explicit transfers between deep targets, rather than a bound on all actual path lengths. Here the four values of $t_s$ are $t,q-1,q-2,q-3$. Thus for
\[
 W(j,h)=N\sum_{i=j}^{q-1}11^i m^{1+i+h}L^{q+3-i-h},
\]
the integral anchor after scaling by $M_0$ is
\begin{equation}\label{eq:anchors}
 F_t=-5\{-33W(t,1)-11W(q-1,2)-22W(q-2,3)+11W(q-3,4)\}.
\end{equation}
In particular $F_{10}-F_{11}=165\cdot11^{10}Nm^{12}L^{q-8}\ne0$. The part of the gcd prime to $L$ divides the coefficient before $L^{q-8}$. Since $5\mid m$ and $\gcd(m,N)=1$, $5\nmid L$. Modulo $L$ the only possibly surviving term of \eqref{eq:anchors} is $-5N11^qm^{q+4}$. Therefore no prime divisor of $L$ other than $11$ occurs. For $v_{11}(L)=1$ the difference bounds the gcd valuation by $11+q-8$. If $v_{11}(L)>1$, the just-listed term has valuation $q$ while every other summand has strictly larger valuation, by $1+i+(q+3-i-h)v_{11}(L)>q$ for the remaining $h\le4$. This gives the claimed common gcd divisor. Now take $D_{\rm ev}=C_2(mL)^{C_3}m^q NL^q$. For any $Y\in Q$ a rational relation lift exists by saturation. Lemma \ref{lem:states} yields an integral event lift $X$ of $D_{\rm ev}Y$. B\'ezout on the two constructed integer event solutions gives an integer event solution $X_0$ of parent output zero and anchor $D_\Phi$. Then $D_\Phi X-\Phi(X)X_0$ is a true relation with parent output $D_\Phi D_{\rm ev}Y$.
\end{proof}

\subsection{A forced vanishing chain with actual old readers}
Let $H$ be a nonnegative multiple of $9$, with $r=q-11-H\ge10$. Take either ten-letter ending $2112112222$ or $2221222222$ and insert immediately after its first $2$ a word of length $H$ with zero state $\mathfrak s=0$. Call the new ending $\kappa$. Put $s_0=1^r\kappa$, and let $s_j$ be obtained by deleting the first $j$ letters of $s_0$ and appending $j$ ones ($0\le j\le r+1$); each length is $q-1$. A state computation from \eqref{eq:nine} gives
\begin{equation}\label{eq:longstates}
 \begin{array}{c|cc|cc}
 &\mathfrak s(s_j)&&(X,Y)_{1s_j}&(X,Y)_{2s_j}\\\hline
 0\le j\le r&4584&&(4,17)&(1,20)\\
 j=r+1&5415&&(7,14)&(4,17)
 \end{array}
\end{equation}
For the two fixed endings and no insertion this is verified at $q=21$; adding nine initial ones has no effect since $\sum_{h=1}^9 V_h=0$. The shift delete-first/append-one first subtracts $lV_{q-1}$ then uses $A_1$; it fixes $4584$ when $l=1$ and gives $5415$ when $l=2$. A zero-state insertion of length divisible by nine contributes zero and preserves the positions modulo nine of all original end letters, so \eqref{eq:longstates} holds for every allowed insertion. For the three source states used here, substitution in \eqref{eq:scaled} and \eqref{eq:classes} yields the complete boundary candidate table below. The head offsets for class $1$ already include $51\cdot27$.
\begin{center}
\footnotesize
\begin{tabular}{lrlrll}
\toprule
$(X,Y)$&$j$&$y$&$U_*$&$k$&head offsets\\\midrule
$(4,17)$&$-8,-7,-6$&$-44,-44,-17$&$-132,-105,-132$&0&$-2454,-2157,-1806$\\
 &$-5,-4,-3,-2$&$-17$&$-105,-78,-51,-24$&1&$-132,165,462,759$\\
 &$0$&$-17$&$30$&2&$-24$\\
$(1,20)$&$-8,-7$&$-47,-20$&$-123,-150$&0&$-2427,-2076$\\
 &$-5,-4,-3,-2$&$-20$&$-96,-69,-42,-15$&1&$-105,192,489,786$\\
 &$0$&$-20$&$39$&2&$3$\\
$(7,14)$&$-8,-7,-6$&$-41$&$-141,-114,-87$&0&$-2481,-2184,-1887$\\
 &$-5,-4,-3,-2$&$-14$&$-114,-87,-60,-33$&1&$-159,138,435,732$\\
 &$0$&$-14$&$21$&2&$-51$\\\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{lem:chain}
For each permissible $\kappa$, there is an event solution $X^\kappa$ over $\mathcal A=\Z[1/(NL)]$ and a reader $a^\kappa$, namely the coefficient at $j=-5$ of $D_{1s_1}$, such that the anterior parent output belongs to $m^{r+5}\mathcal A^{C_{\rm cut}}$, and for all the different endings at the same insertion length,
\begin{equation}\label{eq:readers}
 a^\kappa(X^{\kappa'})=\ind{\kappa=\kappa'}z^5 .
\end{equation}
Moreover for every genuine relation $X\in R'$ with $UX\in R$, $a^\kappa(X)=0$. In fact the necessary vanishing proof uses only the event equation and the indicated old-output readers, not the row-sum equation.
\end{lemma}
\begin{proof}
First show which old outputs suffice to force zero. In the states $4584$ at $s_j$ ($1\le j\le r$), read the first source low parent $-44$; at the terminal pair $5415$ read its first source low parent $-41$ and second source low parent $-44$. Also read each of the total sums of $Z_s,D_{s1}$ for these pairs. Each of those two totals determines the corresponding class-$0$ or class-$1$ input sum by the event equation. We verify all these readers vanish on an old relation. For the original old index $p=H_w+y/27$, the trace definition gives
\begin{equation}\label{eq:oldcutphase}
 \xi p\equiv(X-10Y+\xi y)/27+\delta_w\pmod1,\qquad
 0\le\delta_w=(\xi-\bar\xi)\bar\eta\,\overline{B_w^\sharp}<.0038.
\end{equation}
Indeed $S_w-10H_w=\Tr(\xi\eta B_w^\sharp)$ since $2\eta^2=1-10\eta$. The following lists the old cuts, giving $y$ relative to the indicated centre and the approximate fractional parts before adding $\delta_w$, with errors $<.001$. For the last two rows the centre is always $D_{s2}$ and the cuts are before $Z_s$, between the two targets, and after $D_{s1}$.
\begin{center}
\small
\begin{tabular}{llll}
\toprule
 Reader&$(X,Y)$&$y$&Fractional part\\\midrule
$-44$&$(4,17)$&$-71,-44$&$.336,.532$\\
$-41$&$(7,14)$&$-68,-41$&$.580,.776$\\
$4584$&$(16,23)$&$-374,-239,-77$&$.357,.338,.515$\\
$5415$&$(22,26)$&$-377,-242,-80$&$.446,.427,.604$\\\bottomrule
\end{tabular}
\end{center}
All remain strictly between zero and $1-\xi>.803$ after error, hence are old non-jumps. The first two cut pairs delimit their single low parents. To verify the last two cut triples delimit exactly the stated group totals, the ideal intervals relative to $S_{s2}$ have limiting endpoints
$[-123.296,-85.704]$ for $Z_s$, $[-72.297,-22.260]$ for $D_{s1}$ and left endpoint $-8.852$ for $D_{s2}$. These follow from $(Z/\beta)([e,\beta]-2D)$, $-571/9+Z[-(2D-e),1-2D]$ and $-Z(2D-e)$, since $S_{s2}-S_{s1}=571/9$. Errors are less than $.002$ at late layers. Enlarging by $.21$ gives row intervals for both states $[-122,-85]$, $[-71,-22]$, then from $-8$ onward, relative to $\lfloor S_{s2}\rfloor$. Substituting the five endpoints in \eqref{eq:scaled} yields parent offsets respectively
$(-347,-239,-212,-77,-23)$ and $(-350,-242,-215,-80,-26)$. Consequently the listed three cuts are first parent minus one, last parent of the first group and last parent of the second. The first band's last and the second band's first parents are adjacent. These floors can be verified by the same rational bracket for $\sqrt3$ and $\epsilon$ as above; their margins to floor jumps exceed $.008$.

All these cuts lie in the range required for Lemma \ref{lem:old}: each of the chosen words contains a $2$ and also a $1$. By $f_1(D)=D$ the first $2$ puts its group's left edge at distance at least $N\beta^{q-1}(2\rho+\beta e-D)>59$ to the right of $ND$, even taking its remaining parameter to be $e$. After enlargement, parent rounding and one preceding cut, we still have $p>Dm+3>A_o$ (as $m/N\to\eta$ and $A_o<D(m+1)$). The non-all-$2$ groups have complete parents before $C_{\rm cut}$ by the support gaps. Thus Lemma \ref{lem:old} applies. No intervening support from different groups shares these parents, so the low-parent and the two target-group sums read zero whenever $UX\in R$. In particular the separate input class sums of each source pair are zero.

Now let $a_j$ be the value at $j=-5$ in $D_{1s_j}$. For $1\le j\le r$ the incoming first-class heads to $D_{2s_j}$ arise from the pair $2s_j[:-1]$ (delete last letter), state $1275$; this is $s_{j-1}$ with its initial $1$ replaced by $2$. Its class-$1$ heads on the two sources are respectively
$(-69,228,579,876)$ and $(-42,309,606,903)$.
They do not hit the unique tails $-123,-150,-96$ of $D_{2s_j}$, so positions $-8,-7,-5$ in that source are zero. In the first source, its low parent $-44$ forces $-8,-7$ to sum to zero, and the class-$0$ sum forces $-6$ to vanish. For $2\le j\le r$ the first-source tail $-132$ receives only the previous $a_{j-1}$, whereas $-105$ can receive only the previous second-source $-5$, already zero. Hence $a_j=za_{j-1}$. The last pair has state $5415$. Its first source receives heads from predecessor state $7803$ obtained by changing the first $2$ of $s_r$ to $1$. Those class-$1$ heads are $(48,345,642,939)$ and $(75,372,669)$, all positive. Its negative tails have no heads; $-8,-3,-2$ vanish, low parent $-41$ makes $-7,-6$ sum to zero, and tails $-114,-87$ then make $-5,-4$ sum zero. Subtracting the first-source class sums, both second-source class sums vanish. There $-8,-7$ share a zero parent sum, hence $-6=0$; tails at $-4,-3,-2$ receive no heads, so their vanishing forces $-5=0$ by the class-$1$ sum. Tail $-105$ has no nonzero incoming head, giving $-7=0$ then $-8=0$; tail $-132$ forces $za_r=0$. Back substitution yields $a_1=0$. Insertion does not change the predecessor states or tables by \eqref{eq:longstates}. Thus $a^\kappa(X)=0$ on every true relation with old-relation parent output, as required.

We next construct the event lift. For $h=1,\ldots,4$ put $P_h=1^h s_0[:-h]$ (remove the last $h$ digits); put $C_j=2s_j[:-1]$ for $0\le j\le r$. The following table specifies actual boundary coefficients. The table states of $P_h,C_0,C_j$ are independent of the insertion because the last four digits of the ending are $2$ and the inserted state is zero. The entry for $P_4$ is an actual interior starting row; no other unlisted boundary row is assigned a value.
\begin{center}
\scriptsize
\begin{tabular}{lccrlll}
\toprule
 Pair&state&$l$&position&coefficients&$U_*$&$(k,offset)$\\\midrule
$P_4$&2742&1&1&1&48&$(2,30)$\\
$P_3$&4557&1&0&$z$&30&$(2,-24)$\\
$P_2$&5187&1&$-3,-2,0$&$z^2(1,-1,1)$&$-24,3,3$&$(1,399),(1,696),(2,-33)$\\
$P_1$&8142&1&$-3,-2,0$&$z^3(1,-1,1)$&$-33,-6,-6$&$(1,300),(1,597),(2,-132)$\\
$C_0$&5733&1&0&$-z^3$&39&$(2,-69)$\\
$C_j,j>0$&1275&1&$-4,-3,-2,-1$&$z^{j+3}(-1,1,1,-1)$&$-60,-33,-60,-33$&
$(1,-69),(1,228),(1,579),(1,876)$\\
$s_j$&4584&1&$-8,-7,-5$&$z^{j+4}(1,-1,1)$&$-132,-105,-105$&$(0,-2454),(0,-2157),(1,-132)$\\
$s_j$&4584&2&$-4$&$-z^{j+4}$&$-69$&$(1,192)$\\\bottomrule
\end{tabular}
\end{center}
All source positions have been evaluated by \eqref{eq:scaled}. The two distinct endings give distinct groups; within each family the position of the first $2$ or the length of final ones distinguishes the successive words. The class-$0$ heads enter the lower core tail coverage $[-96,-71]$ in normalized coordinates. Positive class-$1$ heads meet the upper core tail coverage $[3.05,32]$ except $876$, which lies at actual interior position $39$ of state $(X,Y)=(1,20)$, by direct substitution. All other low tails are provided by the preceding table entries with one factor $z$ per move, or by equal-tail cancellation. In particular $P_4$ traces through $P_3,P_2,P_1$ to first-source $-8$ of $s_0$, and $C_0$ supplies second-source $-4$; their initial tails $48,39$ are obtainable at interior positions $3,2$. For $j>0$, first-source $-5$ of $s_{j-1}$ and first-source $-4$ of $C_j$ supply the corresponding next positions. In $P_2,P_1$ the first two terms share a parent; in $C_j$ for $j>0$ the first two and last two share parents in pairs; in first-source $s_j$ the first two share their parent. Their low sums cancel. The other parents of listed single terms are the first interior parent. All class-$0$ and class-$1$ sums are separately zero. Suspend for the moment the two opposite class-$1$ heads from $s_r$. They sum to zero.

Fill first the deepest lower and upper class-$0$ and class-$1$ target interiors using the connected graph, then descend terminal length. Every prescribed parent value here is zero and each entire group has total zero. The table has matched every noninterior low tail; because class sums vanish, incoming-total minus boundary marginal equals the required parent-total minus boundary marginal. At each stage tree filling over $\mathcal A$ solves the two marginals. Send the remaining upper interior heads to the right suffix interior, unless the terminal word has length one when they meet true ramps. These claims follow from the margin inequalities in Appendix \ref{app:boundary}; no table head of class $2$ reaches the all-$2$ group. The two lower bands propagate through their shorter suffixes. Thus all equations except the two suspended heads are solved with zero parent outputs. Now restore those two heads, whose target is $D_{s_r1}=D_{2s_{r+1}}$. Offset $-132$ enters the true row at $-8$, whose head at $-2454$ enters the lower core; offset $192$ enters a core row of that upper group. Assign the original head coefficients times $z$, then propagate by one factor $z$ at each subsequent interior/ramp move. This time do not correct the parent output. All added coefficients are in $z^{r+5}\mathcal A=m^{r+5}\mathcal A$, so the final anterior outputs satisfy the stated condition. On the reader in $D_{1s_1}$ the value is $z^5$. Distinct readers at the same $H$ cannot interact: they require the first source of state $4584$ at position $-5$; all $P_h,C_j$ have other states, the first-2 position and remaining ending distinguish the $s_j$ groups, interiors have positive relative positions, and the final two restored paths start in state $5415$ second source. This proves \eqref{eq:readers} even if some unobserved coordinates overlap.
\end{proof}

\begin{lemma}[Survival in the actual finite kernel]\label{lem:many}
For fixed $H$ as above let $D_H$ be the number of endings. A subgroup of $B$ surjects onto $(\Z/m^r\Z)^d$ for some $d\ge D_H-1$. With $r=q-11-H$, one has $D_H-1\ge\max(1,2^{H-72})$, and hence the elementary-divisor bound \eqref{eq:period-multip}.
\end{lemma}
\begin{proof}
Take a common power $M_1=(NL)^b$ large enough to clear all denominators of the finitely many trial event solutions. Write them as $X^i$ and their readers $a^i$. The actual anchor kernel
$\mathcal K=\{c\in\Z^{D_H}:\sum_i c_i\Phi(M_1X^i)=0\}$ is primitive of rank at least $D_H-1$. For $c\in\mathcal K$, put back actual ramp row representatives and adjust later parent prefixes of $M_1\sum_i c_iX^i$ to zero. These adjustments may be fixed linearly, and do not change middle readers. This gives a true integral relation $Y_c\in R'$ with total sum zero, $UY_c\in m^{r+5}F_m$ by the anterior divisibility and the coprimality of $m,NL$, and $a^i(Y_c)=M_1c_i z^5$. Thus $W_c=UY_c/m^{r+5}$ lies in $Q$. Taking its class in $B$ defines a homomorphism. If $W_c\in R+P$, choose $Y'\in R'$ with $W_c-UY'\in R$. Then $X=Y_c-m^{r+5}Y'$ has $UX\in R$. Lemma \ref{lem:chain} gives $a^i(X)=0$ for all $i$, so $m^{r+5}\mid M_1c_i z^5$. Because $\gcd(m,NL)=1$, $m^r\mid c_i$ for all $i$. Primitivity of $\mathcal K$ implies $c\in m^r\mathcal K$. Thus the kernel of the constructed homomorphism is contained in $m^r\mathcal K$ and its image surjects onto $\mathcal K/m^r\mathcal K$. The argument uses the actual quotient modulo $R$, not a putative injection $Q/P\hookrightarrow O$.

A subgroup or quotient cannot increase $T_H(p,t)$: for a subgroup use the $p$-torsion of $p^{t-1}H$, and for a quotient use $p^{t-1}H/p^tH$ (on the primary part). Thus $T_B(p,rv_p(m))\ge D_H-1$ for every $p\mid m$. To count endings, every allowed length $H$ admits the all-one zero-state insertion. When $H\ge72$, choose any first $H-72$ digits. Among the remaining $72$ each of the nine weights occurs eight times, all-one sum zero. Change $0$ through $8$ digits of each weight from one to two to cancel the initial congruence in $(\Z/9)^4$ weight by weight. This gives at least $2^{H-72}$ zero-state insertions. The two original endings have distinct last nine digits; thus $D_H-1\ge\max(1,2^{H-72})$. For $1\le t\le q-11$ choose
$H=9\lfloor(q-11-\max(10,t))/9\rfloor$. Then $r\ge t$, $r\ge10$, and $H\ge q-t-28$. The stated threshold follows, while $H=0$ gives the full exponent divisor $m^{q-11}$. Since $(m,\tau)=1$, multiplication by $\tau$ is an isomorphism on each $p\mid m$ primary component. The same thresholds hold for $\tau B,\tau O_f$ by exactness of \eqref{eq:exact}.
\end{proof}

\section{The order bound beyond the terminal factor}
\label{app:compress}
This appendix proves the order bound in Theorem \ref{thm:periodic} without interpreting the exponent bound as an order bound. The method is to retain a fixed number of marginals per genuine terminal band, and to use the original restrictions on the resulting integral lattice. The number of these variables is $O(2^q)$, not the number of rows of the entrance matrix.

\begin{lemma}[Compressed integer lifting]\label{lem:compressed}
Let $K=q-c_0$, $\tau=NL^{K+1}$. With $B$ as in \eqref{eq:groups}, the entire tails of the two relevant torsion groups obey
\begin{equation}\label{eq:compressed}
 \log|\tau(Q/P)|+\log|\tau O_f|+\log|\Tor G|=O(2^q\log m).
\end{equation}
\end{lemma}

\begin{proof}
First compress the fine relation. Index interior groups $g=(w,r_0)$ by terminal intervals $I_g=f_w(I_{r_0})=(l_g^*,u_g^*)$, with $|w|\le K$, $r_0=0,1$. Unlike the core estimate, choose entire tail fibres: for a large fixed $R_0$ take
$Y_g=\{v\in\Z:\nu l_g^*N+R_0<v<\nu u_g^*N-R_0\}$,
$B_g=\{i:T<i\le A,\ u_i\in Y_g\}$, $H_g=\{p_i:i\in B_g\}$. Choose $c_0$ large enough that even the shortest retained interval contains margin and at least four complete parent fibres. Different $Y_g$ are disjoint, devoid of ramp labels; different $H_g$ are disjoint intervals in the anterior range. Each $Y_g$ is covered by actual tails, because the upward increment is at most one and the row bounds enclose it. The $B_g$ differ from the real bands only in fixed-width end pieces. With the same slope margin argument as in Lemma \ref{lem:tau}, internal heads of a child group lie in the chosen suffix $Y_g$ and any head in an initial group meets a pure ramp. The associated actual-parent/actual-tail bipartite graphs are connected: within a parent the tail labels run through an integer interval; adjacent such intervals overlap at exactly two labels; intersecting with the same tail range preserves overlap between any two nonempty adjacent parent fibres. Their endpoint margins ensure that all intersected parents are consecutive. The graph thus admits all compatible integer marginals by tree elimination.

Outside these interior groups use the bounded end pieces and all depth-$K$ residual intervals $N f_w([e,2D])$, widened by the fixed tracking error. The number of remaining possible nonzero positions is $O(2^K)$ because $N\beta^K=O(1)$ for the fixed $c_0$. Denote this exterior row set by $D_{\rm ext}$. Coverage follows from the support proof, including possible nontermination. Each omitted coefficient must be zero even for a rational event solution.

Let $y_p$ be the actual anterior parent coefficient. Compress its data to $w_*$: in each $H_g$ retain $\sum y_p,\sum p y_p$; outside the union retain the $y_p$ of fathers of exterior rows, other coordinates necessarily zero. This compression maps the allowed integral support lattice onto the standard integer lattice since each internal interval has adjacent parent numbers, whose two-marginal matrix has determinant one. Use variables $v_*$ consisting of exterior middle coefficients $x_i$, the ramp sums at exterior-event labels (only if they exist), and for each interior three moments
$M_g=\sum_{i\in B_g}x_i$, $C_g=\sum_{i\in B_g}p_i x_i$, $D_g=\sum_{i\in B_g}i x_i$. Write $b_p(x)=\sum_{i\in D_{\rm ext},p_i=p}x_i$ and $E_g=\{i\in D_{\rm ext}:[v_i]_N\in Y_g\}$. The compressed rational equations $A_*v_*=B_*w_*$ are as follows.
\begin{enumerate}
\item Copy the exterior-label event equations, using only exterior rows and ramp sums there. Initial interior exclusive ramp sums are restored separately. No exterior tail can lie on $Y_g$ by construction.
\item Outside the groups impose $y_p=b_p(x)$; in each group impose $M_g=\sum_{p\in H_g}(y_p-b_p(x))$ and $C_g=\sum_{p\in H_g}p(y_p-b_p(x))$.
\item Sum the event equation and its tail-label moment over $Y_g$ to get
\begin{equation}\label{eq:mom}
 \begin{aligned}
 L M_g&=m\left(\sum_{g'} M_{g'}+\sum_{i\in E_g}x_i\right),\\
 L(D_g-2 C_g)&=m\left(\sum_{g'} (11 D_{g'}+2 C_{g'}+(2-lN)M_{g'})
    +\sum_{i\in E_g}[v_i]_N x_i\right).
 \end{aligned}
\end{equation}
The sum is over the retained child groups $g'=(lw,r_0)$. Introduce one extra variable for the bracket in the second equation and split that equality into two, to keep every coefficient $O(m)$.
\item Retain the true row sum:
\[
 \sum_{i\in D_{\rm ext}}(N-c_i)x_i+
       \sum_g\big((N-1)M_g-5D_g-2C_g\big)=0 .
\]
\end{enumerate}
These equations are necessary and sufficient over $\Q$. For sufficiency fill groups in decreasing depth; use the prescribed parent marginals, and tail marginals $m/L$ times the incoming coefficients. Totals agree by the first equation of \eqref{eq:mom}; the second verifies that the constructed first row moment $D_g$ is the prescribed one since the parent moment is fixed and $u_i=i-2p_i$. Then restore the exclusive ramps and later parent prefixes. The anchor is exact. All dimensions and the total number of nonzero terms in $A_*,B_*$ are $O(2^K)$, entries $O(m)$: each external row contributes only its fixed number of head, tail, parent and anchor terms and each retained group contributes a fixed number.

For an integral output the additional necessary and sufficient restrictions are $v_*\in\Z^{\#v_*}$ and, for group depth $j$,
\begin{equation}\label{eq:intcond}
 d_j\mid y_p-b_p(x)\quad(p\in H_g),\qquad
 d_{j+1}\mid x_i\quad(i\in E_g),\quad d_j=NL^j .
\end{equation}
Necessity is exactly the head induction in Lemma \ref{lem:tau}, valid for the entire tail fibre because we retained all its preimages. Its base uses an exclusive pure-ramp head. For sufficiency descend from depth $K$: every incoming head is divisible by $d_{j+1}$, hence every required tail sum by $d_j$, as are parent marginals by hypothesis. Tree filling now gives the row coefficients in $d_j\Z$; the anchor and the ramp completion are valid. When $y$ is replaced by $\tau y$, \eqref{eq:intcond} becomes a homogeneous restriction on the exterior variables. Call its lattice $\mathcal L\subseteq\Z^{\#v_*}$; it contains $\tau\Z^{\#v_*}$. With $T_*=\im_\Q A_*\cap\im_\Z B_*$ and $H_*=A_*\mathcal L$, the exact criterion $\tau y\in P\Leftrightarrow\tau B_*w_*\in H_*$ gives
\begin{equation}\label{eq:exactcompressed}
 \tau(Q/P)\simeq (H_*+\tau T_*)/H_* .
\end{equation}
The compressed output is onto its displayed integral lattice, so this is a genuine kernel/quotient identity, not merely a surjection of rational linear systems. Since $\tau\im_\Z A_*\subset H_*$, the finite group in \eqref{eq:exactcompressed} is a subquotient of $(\im_\Q A_*\cap\Z^{\#\mathrm{rows}})/\im_\Z A_*$ (multiply representatives by $\tau$). Its order is bounded by any nonzero maximal-rank minor of $A_*$; Hadamard's inequality gives $O(2^K\log m)$ for the logarithm. Also Lemma \ref{lem:tau} yields the exact exponent factorization
$\exp(Q/P)=\tau\exp((H_*+\tau T_*)/H_*)$.
For specificity, let $H_0,T_0$ be bases of $H_*,T_*$, $r_*=\rank A_*$. Let $\Delta$ be the gcd of the $r_*$-minors of $H_0$, and let $\Delta'$ be the gcd after adjoining the minors obtained by replacing only one column of $H_0$ at a time by a column of $\tau T_0$. Then $\exp((H_*+\tau T_*)/H_*)=\Delta/\Delta'$. This follows from the unique rational coordinates in $H_0$: a replaced determinant multiplies by the corresponding coordinate, so the ratio is the least common multiple of all their denominators. For rank zero the two gcds are one. The sharp lower divisor in Theorem \ref{thm:periodic} in particular implies $m^{q-11}\mid\Delta/\Delta'$, and its upper divisor gives $\log(\Delta/\Delta')=q\log m+O(\log m)$.

We must still bound the total order after the old lattice has been added. Work in the anterior coarse prefix coordinates $s_p=\sum_{i\le p}y_i$ ($0\le p<C_{\rm cut}$), with total sum as a separate coordinate. Later prefixes are already free in $P$, so these are enough for torsion. For $H_g=[l_g,h_g]$, put $I_g=[l_g,h_g-1]$, $I=\bigcup_g I_g$. The support of new output in these coordinates has the unique integral parameterization
\begin{equation}\label{eq:prefix}
 s^n=\sum_{i\in I}\alpha_i e_i+W b',\qquad
 W_p=\mathbf1_{[p,C_{\rm cut})}
\end{equation}
where $p=h_g$ or an exterior parent outside all groups indexes a column of $W$. The number of such columns is $O(2^K)$. Indeed differences of the prefix units correspond to adjacent coordinate differences of $y$, and the step columns correspond to single parent entries. The compressed data $w_*$ read $b'$ and $A_g=\sum_{i\in I_g}\alpha_i$: the two group moments are $b'_{h_g}$ and $h_gb'_{h_g}-A_g$.

We record the old integral parameters before imposing its anchor. The old phase-$1$ equation used in Lemma \ref{lem:old} has coefficients $m+h,-h,m$ and tails $u_i^o=i-\lfloor\xi i\rfloor$. Denote old prefix sums by $w_i$; a jump is $u_{i+1}^o=u_i^o$. Put $T_o$ last $c_i^o<h$, $A_o$ last $c_i^o<m$, $p_0$ last $v_i^o\le m-h$, and $B_0$ last $v_i^o<m$. These cutoffs are respectively $em,Dm,\beta m,\rho m$ up to bounded error; $T_o<p_0<B_0<A_o$. Put $\zeta=w_{B_0}$, $r_o=h/(m+h)$ and
$F(i)=\max\{t\le A_o:v_t^o\le m+u_i^o\}$. Cumulative summation of the true event equation gives, for all anterior active indices,
\begin{equation}\label{eq:oldrec}
 \begin{aligned}
 &w_i=0\ (i\le T_o),\qquad w_i=\zeta\ (p_0\le i\le B_0),\\
 &w_i=r_o(w_{F(i)}-\zeta)\quad(0\le i\le A_o,\ i\ non-jump),\\
 &m\mid w_i\quad(T_o<i\le p_0).
 \end{aligned}
\end{equation}
For the low-label cumulative sum use the last index of each tail class, exactly the non-jumps. No unwrapped middle head is below the ramp start. The top unwrapped head has a unique ramp partner, forcing $m\mid h x_i$, which is the last divisibility in \eqref{eq:oldrec} upon accumulation. If the last active tail is shared with a ramp (at $u^o_{A_o}=u^o_{A_o+1}$), then $A_o-1$ is a non-jump, $F(A_o-1)=A_o$, and the compensation at this boundary requires only $m\mid\zeta$, already imposed. All other ramp totals are independently fixed by the event. The old row-sum anchor has value
$\varphi(w)=\sum_{i=1}^{A_o-1}(10+2\ind{i\text{ jump}})w_i+(m-c^o_{A_o})w_{A_o}$, by summation by parts. This supplies all old equations, not just a reference model.

For $i<A_o$, $v^o_{i+1}-m\le u_i^o$ implies $F(i)>i$; if $A_o$ is a non-jump its self-equation gives $w_{A_o}=-h\zeta/m$. With $\zeta=0$, a free jump value determines a disjoint predecessor tree: an edge is a non-jump $i<F(i)$, with coefficient $r_o$. Roots whose trees hit a forced-zero prefix are forbidden. The leaves of every usable tree are in $(T_o,p_0)$ (if $v_t^o\ge m$ there is a smaller child at the last row of the tail $v_t^o-m$; if $v_t^o<m$ it must be before $p_0$). Thus a tree of maximum depth $j$ has integral root step $m(m+h)^j$ by coprimality and \eqref{eq:oldrec}, and this step suffices. All roots are independent in the coordinate $\zeta=0$ sublattice. Tree supports at depth $j$ lie within fixed error of the intervals $m f_{1^j}(I_0)$: each descending step satisfies $t/m=f_1(i/m)+O(1/m)$. Iterating bounds the error by a geometric sum; every chain is strictly decreasing, so after length $q+O(1)$ it lies in a fixed-width interval near $Dm$ and can spend only boundedly many further steps there. Conversely any root well inside its band has all its descendants in the preceding band: the error pulled back along a path is bounded by the same geometric sum. It has $12$ children when it is a jump and each interior non-jump below it has $11$ children, from the consecutive tail labels between $v_t^o-m$ and $v_{t+1}^o-m$. Consequently for each depth $j$ at most a fixed number of roots fail the retained interval margin; beyond $K$ a fixed total number are lost except for the $O(1+\log m)$ boundary roots. All retained interior trees of equal depth have the same per-level multiplicities, coefficients $m(m+h)^l h^{j-l}$ at suffix level $l$, and the same anchor. Their supports lie in the corresponding $I_g$, with no earlier-ramp compensation there: the first possible unwrapped middle head is above $u^o_{C_{\rm cut}}$ by the strict inequality in Lemma \ref{lem:old}. At any pure-ramp jump after $A_o$ one has a free unit prefix of anchor zero.

For general $\zeta$, solve the non-jumps from large to small using \eqref{eq:oldrec}; each is a rational combination of at most one root and $\zeta$, with coefficients of height $\exp(O((\log m)^2))$ because each chain has length $O(\log m)$. A forced root has the same height after at most the chain-length extra reverse steps. The allowed $\zeta$ form an integer ideal, generated by a single positive value if nonzero. A rational solution with $\zeta=1$ can be chosen with free roots zero; its denominator can be cleared with $m(h(m+h))^{O(\log m)}$, including the final ramp integrality. The minimal positive generator is no larger. Lift it integrally, reduce any free root modulo its individual step, and back substitute with the same chains. This gives a generator of height $\exp(O((\log m)^2))$, also for its anchor. All remaining old integral solutions before the anchor are generated by these tree columns, the independent pure-ramp units, and this optional single generator. The anchor itself is one actual integer equation.

Write the old anterior prefix columns and anchor as $R_o t,\varphi_o t$. First separate the pure-ramp units outside $I$ of \eqref{eq:prefix}, at positions $J_o$. For the rest, aggregate the old interior pure-ramp units by their containing $I_g$, and aggregate the interior tree parameters by depth; keep all exceptional columns separately. This is a surjective integer map onto a vector $\bar t$ of length $O(2^K)$. The old anchor, prefix coordinates outside $I$ and $J_o$, and total prefix sums on each $I_g$ depend only on $\bar t$, since all retained trees of a given depth contribute equal amounts on every such interval. Except $O(1+\log m)$ aggregated tree and exceptional columns these reduced coefficients have polynomial size in $m$; the exceptional columns have height $\exp(O((\log m)^2))$.

For given total anterior prefix $s$, form a single integer-coefficient system $A_*' V=B_*'s$, $V=(v_*,b',\bar t)$, by imposing the old anchor $\varphi_o t=0$, $s_i=(Wb'+R_o t)_i$ for $i\notin I\cup J_o$, and in the compressed fine equations substitute
$\alpha_i=s_i-(Wb'+R_o t)_i$ only through the sums on each $I_g$. These are all rational constraints, because the older parameter sums can be arbitrarily split over $\Q$, and the independent $J_o$ units fill the remaining coordinates. Hence $S=\{s\in\Z^{C_{\rm cut}}:B_*'s\in\im_\Q A_*'\}$ is exactly the shared saturation of $R+P$ and $R+Q$ in anterior coordinates. This presentation has $O(2^K)$ variables and at most $O(m)$ rows. All but $O(1+\log m)$ columns are bounded by $m^{O(1)}$, exceptional ones by $\exp(O((\log m)^2))$. These are polynomial-height assertions for the compressed columns, not for a full uncompressed diagonalization.

For $\tau O_f$, let $\mathcal V_O$ consist of integer $V$ for which the aggregated old parameters admit an integral splitting and the homogeneous fine divisibilities \eqref{eq:intcond} are satisfied. In these divisibilities the new prefix is $\tau s-(Wb'+R_ot)$; the term $\tau s$ drops from the congruences since $d_j\mid\tau$. One must allow the splitting and all congruences simultaneously. The $J_o$ units complete their positions integrally. Then $\tau s\in R+P$ precisely if $\tau B_*'s\in A_*'\mathcal V_O$. For $\Tor G$, let $\mathcal V_G$ allow rational $v_*,b'$ and integral $\bar t$, with $(Wb'+R_ot)_i\in\Z$ for $i\in J_o$. This last condition is independent of the splitting, and is sufficient to restore the old integer units there. No fine divisibility is needed here: after subtracting an old integral relation the new output is integral, and rational liftability is exactly membership in $Q$. Thus $s\in R+Q$ iff $B_*'s\in A_*'\mathcal V_G$. Taking $T'=B_*'S$ yields the exact groups
\[
 \tau O_f\simeq (\tau T'+A_*'\mathcal V_O)/A_*'\mathcal V_O,\qquad
 \Tor G\simeq(T'+A_*'\mathcal V_G)/A_*'\mathcal V_G .
\]
The latter rational image need not itself be discrete. We do not need discreteness: $\tau\Z^{\#V}\subseteq\mathcal V_O$ (split each aggregate into one integer column, then scale) and $\Z^{\#V}\subseteq\mathcal V_G$ directly. Hence both groups are subquotients of the lattice saturation defect $(\im_\Q A_*'\cap\Z^{\#\mathrm{rows}})/\im_\Z A_*'$; for the former use multiplication by $\tau$ as before. Bound its determinant by any maximal nonzero-rank minor. Hadamard applied by columns gives logarithm $O(2^K\log m+(\log m)^3)=O(2^q\log m)$, because there are only $O(\log m)$ exceptional high columns and $q\asymp\log m$. Together with \eqref{eq:exactcompressed} this proves \eqref{eq:compressed}.
\end{proof}

\end{document}